\documentclass[11pt]{amsart}
\usepackage{amssymb,mathtools,enumitem,etoolbox}
\usepackage[hidelinks]{hyperref}
\setlist[enumerate]{font=\upshape}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{claim}[theorem]{Claim}
\newtheorem{fact}[theorem]{Fact}
\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\DeclareRobustCommand{\foreignlanguage}[2]{{\language255 #2}}

\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase}{}{}{}
\makeatother
\author[Y. Ishida and K. Takeuchi]{Contributed by Yawara Ishida and Kota Takeuchi}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\T}{\mathcal{T}}
\newcommand{\C}{\mathfrak{C}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\gen}[1]{\langle #1\rangle}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\PGL}{PGL}

\title[Groups with a homogeneous pregeometry]{Noncommutative groups with a homogeneous pregeometry}
\date{Version 4, 30 December 2026}

\begin{document}

\begin{abstract}
Strongly minimal groups are abelian, by a theorem of Reineke. We construct a countable nonabelian group $G$ with a closure operator that behaves like linear span: if two elements lie outside the closure of a finite set, then an automorphism of $G$ fixes this set pointwise and maps one element to the other. So the non-classical groups of Hyttinen, Lessmann and Shelah exist. Two elementary extensions of $G$ answer two more questions. One is a nonabelian quasi-minimal group, which refutes a conjecture of Gogacz and Krupiński. The other is a nonabelian regular group with a generically stable generic type, which answers a question of Pillay and Tanović. The closure comes from derivations into a division ring, and $G$ is built by amalgamation along trees. One step confirms a conjecture of Jaikin-Zapirain: locally indicable groups are $L^2$-subgroup rigid. Whether non-classical groups arise in stable homogeneous models or excellent classes remains open.
\end{abstract}

\maketitle

\noindent\textbf{About this paper.} This paper is part of a project on open problems in model theory \cite{OpenProblems}. AI agents found its results and proofs and wrote most of the text. Other AI agents reviewed the proofs in two ways, independently of each other: one reconstructed them from the statements of the theorems and, where needed, of intermediate lemmas, and another tried to refute them. People were involved, but no human expert has checked the proofs, and there may be mistakes. Those who make this paper public do not claim to have discovered its results or proofs, and they claim no priority. Please keep this in mind when you cite it.

\section{Introduction}

\subsection{Three questions}\label{sec:questions}

An infinite group is \emph{strongly minimal} if every subset that is defined by a first-order formula in one variable, with parameters from the group, is finite or has a finite complement, and if this remains true in all elementary extensions. Here an \emph{elementary extension} of a group $G$ is a group $H$ that contains $G$ such that every first-order statement about elements of $G$ is true in $H$ if and only if it is true in $G$. We write $G\preceq H$. Strongly minimal groups are abelian, by a theorem of Reineke \cite{Rei}; see also \cite[p.~2]{Hay}.

One simple case of the theorem shows what the word ``finite'' does. Let $a$ be an element of infinite order. Its centralizer $C(a)=\{x:xa=ax\}$ is defined by a formula, and it contains all powers of $a$. So in a strongly minimal group its complement is finite. If $C(a)$ were not the whole group, then one of its cosets would be an infinite subset of the complement. Hence $a$ commutes with all elements. If we replace ``finite'' by ``countable'', then this argument stops at once, because $C(a)$ may be countable and infinite.

There are three natural ways to weaken strong minimality, and each time it has been asked whether the group is still abelian.

\emph{Countable sets in place of finite ones.} An uncountable group is \emph{quasi-minimal} if every subset that is definable with parameters is countable or has a countable complement. This condition concerns not only centralizers, but all formulas in one variable, however many quantifiers they contain, and this makes it difficult to construct such groups. Maesono wondered in 2007 whether quasi-minimal groups are abelian \cite[p.~70]{Mae}, and Gogacz and Krupiński conjectured this \cite[Conjecture~1]{GK}.

\emph{Only the geometry.} In a strongly minimal group there is a notion of closure, the algebraic closure, that behaves like the linear span in a vector space. There are bases and a dimension, and if two elements lie outside the closure of a finite set $A$, then no formula with parameters from $A$ distinguishes them. Hyttinen, Lessmann and Shelah \cite{HLS} studied groups of which only this is assumed, in a strong form: there is a closure operator of this kind, and if two elements lie outside the closure of a finite set $A$, then some automorphism fixes every element of $A$ and maps one of them to the other. If such a group is not abelian, they call it \emph{non-classical}. They asked whether non-classical groups exist \cite[Question~1.12]{HLS}.

\emph{Only the generic elements.} An element outside the closure of $A$ is often called generic over $A$. Pillay and Tanović \cite{PT} do without a closure operator. They work in a very large group $\C$ and describe the generic elements by a complete type, that is, by a consistent set $p$ of formulas in one variable $x$, with parameters from $\C$, that contains every such formula or its negation, and that contains $x\ne c$ for every $c\in\C$. An element is generic over $B$ if it satisfies all formulas in $p$ with parameters from $B$. Roughly, $\C$ is \emph{regular} if $p$ can be chosen with the following property, for all sets $B$ that are much smaller than $\C$: if $a$ is not generic over $B$, then every element that is generic over $B$ is also generic over $B\cup\{a\}$. For the linear span this is clear, because then $a$ lies in the span of $B$. If $\C$ is regular, then $p$ is called its \emph{generic type}. The exact definition is recalled in Section~\ref{sec:regular}. Pillay and Tanović asked whether regular groups are abelian \cite[Section~3]{PT}; this is also Question~2 in \cite{GK}.

In all three cases the group need not be abelian, and one countable group $G$ is behind all three answers. They are in the following table.

\begin{center}
\begin{tabular}{lll}
\hline
Question & Asked in & Answer \\
\hline
Do non-classical groups exist? & \cite{HLS} & yes: $G$, countable \\
Are quasi-minimal groups abelian? & \cite{Mae}, \cite{GK} & no: $M$, of cardinality $\aleph_1$ \\
Are regular groups abelian? & \cite{PT}, \cite{GK} & no: $\C$, very large \\
\hline
\end{tabular}
\end{center}

The groups $M$ and $\C$ are elementary extensions of $G$. We first describe $G$, without saying how it is constructed, and then how one gets from $G$ to $M$ and to $\C$.

\subsection{A group with the symmetry of a vector space}

A \emph{pregeometry} on a set $X$ is a map $\cl$ from the subsets of $X$ to the subsets of $X$ that has the following properties of the linear span, for all $A\subseteq X$ and $x,y\in X$. We have $A\subseteq\cl(A)=\cl(\cl(A))$. The set $\cl(A)$ is the union of the sets $\cl(A_0)$, where $A_0$ runs through the finite subsets of $A$. If $x\in\cl(A\cup\{y\})\setminus\cl(A)$, then $y\in\cl(A\cup\{x\})$. A set $A$ is \emph{closed} if $\cl(A)=A$, and it is \emph{independent} if $a\notin\cl(A\setminus\{a\})$ for all $a\in A$. As in a vector space, there are bases, that is, independent sets with the closure $X$, and all bases have the same cardinality, the \emph{dimension}.

\begin{definition}[{\cite[Definitions 1.1 and 1.11]{HLS}}]\label{def:nonclassical}
An infinite group $G$ \emph{carries an $\omega$-homogeneous pregeometry} if there is a pregeometry $\cl$ on $G$ of dimension $\abs G$ such that, for every finite set $A\subseteq G$ and all $x,y\in G\setminus\cl(A)$, some automorphism of the group $G$ preserves $\cl$, fixes $A$ pointwise and maps $x$ to $y$. A group is \emph{non-classical} if it is not abelian and carries an $\omega$-homogeneous pregeometry.
\end{definition}

The basic example, which is abelian, is the additive group of a vector space over $\QQ$ of infinite dimension, with the linear span as the closure. Our first result says that a nonabelian group can have the same symmetry.

\begin{theorem}\label{thm:main}
Let $\kappa$ be an infinite cardinal, for example $\aleph_0$. There are a nonabelian group $G$ of cardinality $\kappa$ and a pregeometry $\cl$ on $G$ of dimension $\kappa$ with the following properties.
\begin{enumerate}[label=(\roman*)]
\item\label{main:hom} For every finite set $A\subseteq G$ and all $x,y\in G\setminus\cl(A)$ there is an automorphism of $G$ that fixes $A$ pointwise and maps $x$ to $y$.
\item\label{main:inv} Every automorphism of $G$ preserves $\cl$.
\item\label{main:conj} We have $\cl(\varnothing)=\{1\}$, and any two nontrivial elements of $G$ are conjugate. Moreover, $G$ is simple, torsion-free and divisible.
\end{enumerate}
\end{theorem}

So $G$ is a non-classical group. The theorem does not say whether such groups occur in the structures that led to the question in \cite{HLS}; see Section~\ref{sec:open}. In the rest of the introduction $G$ is countable, unless we say otherwise. This is the case that matters: from one countable example one also obtains examples in all larger cardinalities by standard methods; see Remark~\ref{rem:cardinals}.

Why is this not obvious? For vector spaces, the symmetry comes from two facts: every independent set can be extended to a basis, and every bijection between two bases extends to an automorphism. The first fact is true for every pregeometry. The second one fails already for nonabelian free groups. They have a good notion of closure, which is described in Section~\ref{sec:idea}, and every set of free generators is a basis for it. If we replace one of the free generators, say $a$, by $a^2$, then we still have a basis. But no automorphism maps $a$ to $a^2$, because $a^2$ is a square and $a$ is not. In a group as in Theorem~\ref{thm:main} there has to be such an automorphism. In fact, if $a\ne1$ and $m\ge1$, then $a$ and $a^m$ lie outside $\cl(\varnothing)$, so some automorphism maps $a^m$ to $a$, and $a$ is an $m$-th power. The same symmetry is needed over every finite set $A$. We therefore have to add automorphisms, and with them new elements, again and again. The danger is that the independence of the old elements is lost on the way. If the closure of some finite set became the whole group, then property \ref{main:hom} would say nothing about this set.

\subsection{Two elementary extensions of the same group}\label{sec:two}

In this subsection $G$ can be any countable non-classical group, for example the group in Theorem~\ref{thm:main}. The main tool is one consequence of the symmetry. Let $\varphi(x,\bar b)$ be a formula with one variable $x$ and parameters $\bar b$ in $G$. An automorphism of $G$ that fixes $\bar b$ maps the set of all solutions of $\varphi(x,\bar b)$ onto itself. By homogeneity, therefore, \emph{either all elements outside $\cl(\bar b)$ satisfy $\varphi(x,\bar b)$, or none of them does}. It does not matter how complicated the formula is. So the subset $X$ of $G$ that is defined by $\varphi(x,\bar b)$ is either small, which means contained in $\cl(\bar b)$, or large, which means that it contains the complement of $\cl(\bar b)$.

This is close to strong minimality. But $G$ is countable, and we want to say something about elementary extensions, which come without a closure operator. There are two ways to use the dichotomy.

\emph{First way: keep the closures countable.} Every closed subset of $G$ of infinite dimension is itself a copy of $G$, also if it is not the whole group. So, the other way round, $G$ is a proper closed subgroup of a larger copy of $G$, and this can be repeated $\omega_1$ times. The union $M$ of these copies has the cardinality $\aleph_1$. It is an elementary extension of $G$, because for every finite tuple in a smaller copy there is an isomorphism from the larger copy to the smaller one that fixes this tuple. The closure of a finite set does not grow on the way. It stays countable. Hence every definable subset of $M$ is countable or has a countable complement.

\emph{Second way: recognize the large sets by the group operation.} The set $X$ is large if and only if every element of $G$ is a product of two elements of $X$, in short $XX=G$. Indeed, closed sets are subgroups; see Lemma~\ref{lem:small-large}. So if $X\subseteq\cl(\bar b)$, then $XX\subseteq\cl(\bar b)\ne G$. If $X$ is large and $g\in G$, choose $t$ outside the closure of $\bar b$ and $g$. Then $t$ and $t^{-1}g$ are both outside $\cl(\bar b)$, so they lie in $X$, and $g$ is their product. The condition $XX=G$ is a first-order statement about $\bar b$. So it makes sense in all elementary extensions, although the closure operator does not. We use it in an elementary extension $\C$ that is \emph{sufficiently saturated}, which means roughly that $\C$ contains a solution of every consistent set of formulas in $x$ with not too many parameters. The formulas that define a subset $X$ of $\C$ with $XX=\C$ form a complete type $p$. Whether $\varphi(x,\bar b)$ belongs to $p$ is expressed by a formula in $\bar b$ without any other parameters, and so one says that $p$ is \emph{definable over the empty set}. Moreover, $p$ has the property that makes $\C$ a regular group. The reason lies in $G$. If $a\in\cl(\bar b)$, then $\bar b$ and $a$ together have the same closure as $\bar b$. Hence, if $Z$ is a small set that is defined with the parameters $\bar b$, and if one formula with the parameters $\bar b$ and $z$ defines a small set $X_z$ for every $z\in Z$, then the union of the sets $X_z$ is contained in $\cl(\bar b)$, and so it is small. The closure itself need not be expressible in first-order logic, but this statement about small sets is, and so it carries over to $\C$. There it gives what regularity asks for: if $a$ lies in a small set that is defined with parameters from $B$, then an element that lies in no small set with parameters from $B$ lies in no small set with parameters from $B\cup\{a\}$ either.

\begin{theorem}\label{thm:extensions}
Let $G$ be a countable non-classical group.
\begin{enumerate}[label=(\alph*)]
\item\label{fo:qm} $G$ has an elementary extension $M$ of cardinality $\aleph_1$ that is a quasi-minimal group.
\item\label{fo:reg} Every sufficiently saturated elementary extension $\C$ of $G$ is a regular group. Its generic type is definable over the empty set and generically stable.
\end{enumerate}
\end{theorem}

Both groups are nonabelian, because they contain $G$. By Theorem~\ref{thm:main} there is such a group $G$. So Conjecture~1 of \cite{GK} is false, and the answer to the question of Pillay and Tanović is no. What generically stable means is recalled in Section~\ref{sec:regular}. The group $\C$ can be chosen as an elementary extension of $M$, and then $G\preceq M\preceq\C$. But the proof does not go along this chain. It goes from $G$ in two directions, and the construction of $\C$ and $p$ does not use $M$:
\[
M\ \xleftarrow{\ \text{copies of $G$, each closed in the next}\ }\ G\ \xrightarrow{\ \text{the formulas with $XX=G$}\ }\ (\C,p) .
\]

These are three different groups: $G$ is countable, $M$ has the cardinality $\aleph_1$, and $\C$ is very large. The following table shows which of the three properties they have.

\begin{center}
\begin{tabular}{llll}
\hline
Group & Non-classical? & Quasi-minimal? & Regular? \\
\hline
$G$ & yes & no & not sufficiently saturated \\
$M$ & not known & yes & not sufficiently saturated \\
$\C$ & yes, for some $\C$ & no & yes \\
\hline
\end{tabular}
\end{center}

In a sufficiently saturated group, infinite definable sets are uncountable. The group $G$ is countable, and so it is neither quasi-minimal nor sufficiently saturated. For $M$ and $\C$ we use Reineke's theorem. If a sufficiently saturated group is quasi-minimal, then every definable subset is finite or has a finite complement. By saturation, this remains true in all elementary extensions, and so the group is abelian. Hence $M$ is not sufficiently saturated, and $\C$ is not quasi-minimal. We call only sufficiently saturated groups regular, as in \cite{PT}. In a later version of \cite{GK} a group is also called regular if its sufficiently saturated elementary extensions are regular. In this wider sense $G$ and $M$ are regular, too.

If $\C$ is suitably chosen, then it is also non-classical; see Remark~\ref{rem:cardinals}. In general we do not know whether $M$ is non-classical, because an automorphism of one of the countable copies need not extend to $M$, as far as we know. For one special group $G$, which we will construct in a sequel, $M$ can be chosen non-classical; see Section~\ref{sec:open}.

\subsection{Where the questions come from, and what was known}

Non-classical groups are the one exception in the main theorems of \cite{HLS}, which extend a theorem of Hrushovski on stable theories beyond first-order logic. There a large model interprets a group $G$ as soon as two types satisfy a certain condition on dimensions. Then either the model interprets a non-classical group, or $G$ is abelian, or it is the group of affine transformations or the group $\PGL_2$ over an algebraically closed field \cite[Theorem 0.1]{HLS}. In the same way, by a theorem of Kangas \cite[Theorem 5.28]{Kan}, a Zariski-like structure interprets an algebraically closed field or a non-classical group, unless its pregeometry is \emph{locally modular}. This means that the dimension formula for subspaces of a vector space holds for closed sets of finite dimension whose intersection has positive dimension. Kangas notes that the existence of non-classical groups is an open question and would be remarkable in itself \cite[p.~2]{Kan}. Hyttinen had studied such groups before, with a stronger form of homogeneity, as bad groups \cite{Hyt}; see \cite[Section 1]{HLS}.

A good deal was known about non-classical groups before one was known to exist. If $G$ is non-classical, then its center $Z(G)$ has dimension $0$, any two nontrivial elements of $G/Z(G)$ are conjugate, $G/Z(G)$ is torsion-free and divisible, and the first-order theory of $G$ is unstable \cite[Theorem 1.10]{HLS}. It even has the strict order property \cite[p.~2]{Hay}. Haykazyan proved that a group with a locally modular homogeneous pregeometry is abelian \cite[Theorem 1]{Hay}. So the pregeometry in Theorem~\ref{thm:main} is not locally modular. Kudaibergenov embedded every group into a nonabelian group with a homogeneous pregeometry in a weaker sense, where one of the axioms or the homogeneity is relaxed \cite[Sections 3 and 5]{Kud}.

The two first-order questions were known to be equivalent: a nonabelian quasi-minimal group exists if and only if a nonabelian regular group exists \cite[Corollary 1.1]{Moc}, \cite[Corollary 3.4]{Hay2}, and then there is one with exactly one nontrivial conjugacy class \cite[Lemma 3.1]{GK}. What is new is that these groups exist, and that Theorem~\ref{thm:extensions} gives both of them directly, as elementary extensions of any prescribed countable non-classical group. The way from a homogeneous pregeometry to a generically stable regular type is also close to a theorem of Pillay and Tanović \cite[Proposition~4.1 and Theorem~3(ii)]{PT}; see Remark~\ref{rem:PT}. Gogacz and Krupiński constructed a group of cardinality $\aleph_1$ in which all nontrivial elements are conjugate and have countable centralizers, and they left open whether it is quasi-minimal. In the positive direction, a quasi-minimal pure group is abelian if some partial order that is definable without parameters has an uncountable chain \cite[Theorem 1.1]{Moc}.

\subsection{Two uncountable models of one theory}\label{sec:models}

Our construction begins with a free group. For an infinite set $S$ let $G(S)$ be the group that we obtain if we begin with the free group on $S$. It has the cardinality $\abs S$.

\begin{theorem}\label{thm:chain}
Let $S\subseteq T$ be infinite sets. Then $G(S)$ is, in a natural way, a subgroup of $G(T)$, and $G(S)\preceq G(T)$.
\end{theorem}

Let $G=G(\omega)$. Then $G$ has two quite different elementary extensions of cardinality $\aleph_1$. One is the quasi-minimal group $M$, in which the closures of all finite sets are countable. The other one is the group $G(\omega_1)$. It has the symmetry of Theorem~\ref{thm:main}, but the closure of every nontrivial element is uncountable. In $G(\omega_1)$ the set of all square roots of a basis element and its complement are both uncountable, and so the group is not quasi-minimal; see Proposition~\ref{prop:large}. In a sequel we will construct a group of cardinality $\aleph_1$ that is both non-classical and quasi-minimal; compare Question~\ref{q:small}.

The generic type of $\C$ is generically stable, but this does not mean that the theory of $G$ is tame. Besides the strict order property it has the tree property of the second kind; see Remark~\ref{rem:wild}.

\subsection{The idea of the construction}\label{sec:idea}

\emph{The closure.} We define the closure by means of derivations. A group is \emph{locally indicable} if every nontrivial finitely generated subgroup of it has an infinite cyclic quotient. Free groups have this property, for example. If $G$ is locally indicable, then its group algebra $\QQ[G]$ embeds in a canonical way into a division ring $D_G$, its \emph{Hughes-free} division ring; see Section~\ref{sec:hughes}. A \emph{derivation} is a map $\delta$ from $G$ to a vector space over $D_G$ such that $\delta(gh)=\delta(g)+g\delta(h)$ for all $g,h\in G$. For $A\subseteq G$ let $\cl_G(A)$ be the set of all $g\in G$ at which every derivation vanishes that vanishes on $A$. This is a form of linear dependence, and so $\cl_G$ is a pregeometry. By the product rule its closed sets are subgroups, and as it is defined by the group alone, all automorphisms of $G$ preserve it. If $G$ is free, then the closure of a finitely generated subgroup $H$ is the largest one among the subgroups of least rank that contain $H$ \cite[p.~3]{JZ}. For example, in the free group on $a$ and $b$ the closure of $a^2$ is $\gen a$.

\emph{One step.} Let $A\subseteq G$ be finite, $F=\cl_G(A)$ and $x,y\in G\setminus F$. We want an automorphism that fixes $F$ pointwise and maps $x$ to $y$. It turns out that $F$ and $x$ generate the free product $F*\gen x$, and $F$ and $y$ generate $F*\gen y$. So there is an isomorphism between these two subgroups that is the identity on $F$ and maps $y$ to $x$. We take two copies of $G$ and glue them along this isomorphism: the two copies of $F$ are identified, and the element $y$ of the first copy is identified with the element $x$ of the second copy. In the resulting group we have two embeddings of $G$ that agree on $F$, and the second maps $x$ to the element to which the first maps $y$. This is a first approximation to the automorphism that we want. Now we take many copies of $G$ and glue them in the same way along a tree, for all triples $(A,x,y)$ at once. The tree is the Cayley graph of a free group. The free group acts on it by multiplication from the left, and this action gives automorphisms of the new group. One of them fixes $A$ pointwise and maps $x$ to $y$. Moreover, all automorphisms of $G$ extend to the new group. After $\omega$ steps we have a group as in Theorem~\ref{thm:main}.

\emph{The difficulty.} The next step needs a closure operator on the new group. We get one if this group is locally indicable. Amalgams of locally indicable groups need not have this property; Higman's group is an example \cite[Proposition 3.14 and its proof]{FS}. They have it if the amalgamated subgroup is cyclic, by a theorem of Karrass and Solitar, and some other cases are known; see \cite[p.~2 and Theorem 1.2]{FGS}. Moreover, the closure must not change on the old group. We therefore look at finitely generated pieces. We call a finitely generated locally indicable group \emph{good} if its closed subgroups are finitely generated and if it satisfies two conditions on its homology and its division ring. All groups in our construction are unions of good groups. Theorem~\ref{thm:good} collects what we need to know about good groups, and the whole construction rests on this theorem alone. The main point is that gluing good groups as above, along a finite tree, gives a good group. The proof of Theorem~\ref{thm:good} takes the second half of the paper. It has three hard steps. The first one holds for every locally indicable group $G$. In the other two we work with a finite tree of good groups, and ``the new group'' is their amalgam. The full construction is a directed union of such finite pieces.
\begin{enumerate}[label=(\arabic*)]
\item\label{hard:torsion} \emph{The cosets of a closed subgroup can be told apart by derivations.} Let $H$ be a closed subgroup of $G$. A derivation that vanishes on $H$ is constant on each coset $gH$. We show that for some such derivation the values at the cosets $gH\ne H$ are linearly independent over $\QQ$; this is Theorem~\ref{thm:closed}, in the language of modules. It is the heart of the proof. The other two steps need it, because it leads to a control over the intersections of $F$ and $F*\gen x$ with all other subgroups. The idea is to use derivations whose values are functions on $G$. Such a derivation is the difference between one function and its translates. We may apply an arbitrary map to the values of this function, and in this way we can separate one coset from finitely many others.
\item\label{hard:li} \emph{The new group is locally indicable} (Section~\ref{sec:li}). This gives us a division ring and a closure operator for the new group, so that the construction can be repeated. We have to show that the first Betti number, that is, the rank of the abelianization, is positive for every nontrivial finitely generated subgroup. If $G$ is good, then the groups $F$ and $F*\gen x$ from above meet every finitely generated subgroup $Y$ of $G$ in a finitely generated group whose first Betti number is at most that of $Y$ (Lemma~\ref{lem:intersection}). This is what we need, because gluing two groups along a common subgroup lowers the sum of their first Betti numbers by at most that of the common subgroup.
\item\label{hard:fg} \emph{The closed subgroups of the new group are finitely generated} (Section~\ref{sec:closed}). Otherwise the construction could not be repeated, because step \ref{hard:li} works only for gluing along finitely generated groups. (In the group at the end not every closed subgroup is finitely generated: the whole group is closed, and its dimension is infinite.) A closed subgroup is the fundamental group of a graph of groups, and this graph may be infinite. The main point is that all but finitely many of the groups in this graph are trivial.
\end{enumerate}

Several tools come from recent work of Antolín, Jaikin-Zapirain and Linton on group algebras \cite{AJZ}, \cite{JL2}. The sources are named at the end of the sections.

\subsection{A consequence for group algebras}\label{sec:rigid}

This subsection is not needed for the rest of the introduction. Step \ref{hard:torsion} of the proof yields a statement on group algebras. Let $G$ be a locally indicable group. For a subgroup $H$ of $G$, let $I_H$ be the augmentation ideal of $\QQ[H]$, which is spanned by the elements $h-1$ with $h\in H$. Jaikin-Zapirain calls $G$ \emph{$L^2$-subgroup rigid} if for every finitely generated subgroup $H$ there is a subgroup $\widetilde H$ such that the $D_G$-torsion of the $\QQ[G]$-module $I_G/\QQ[G]I_H$ is $\QQ[G]I_{\widetilde H}/\QQ[G]I_H$. Here the $D_G$-torsion of a module $N$ is the kernel of the map $N\to D_G\otimes_{\QQ[G]}N$. It is conjectured in \cite[Conjecture 4]{JZ} that all locally indicable groups have this property.

\begin{theorem}\label{thm:rigid}
Every locally indicable group is $L^2$-subgroup rigid. The condition holds for all subgroups $H$, not only for finitely generated ones, and $\widetilde H$ is the closure $\cl_G(H)$ of Section~\ref{sec:idea}.
\end{theorem}

This was known for free groups \cite[Theorem 1.1]{JZ}, \cite{Le}, for finitely generated torsion-free virtually free-by-cyclic groups \cite[Theorem 7.7]{JKS}, and, under an assumption on Hughes-free division rings, for locally indicable groups that have a free normal subgroup with an amenable quotient \cite[Theorem 1.1]{Wan}. Le and Wang consider all fields in the place of $\QQ$. Our proof, too, works over other fields; see the end of Section~\ref{sec:rigidity-proof}.

\subsection{What remains open}\label{sec:open}

The groups in Theorem~\ref{thm:main} are abstract groups, and the most important applications are still missing.

\begin{question}[{\cite[Question 1.12]{HLS}}]
Can non-classical groups arise in the contexts of \cite{HLS}, that is, in stable homogeneous models or in excellent classes?
\end{question}

Both contexts lie outside first-order logic, and for the definitions we refer to \cite{HLS}. In particular, we do not know whether the second case in the theorem of Kangas occurs. One reason why our groups do not help directly is the size of the closures. In the applications in \cite{HLS} the model is generally uncountable, and the closure of a finite set is smaller than the model \cite[Remark 1.2]{HLS}. In our uncountable groups $G(S)$ the closure of every nontrivial element is as large as the group, and for $M$ we do not know the symmetry. In a sequel to this paper we will construct a countable non-classical group $R$ with an elementary extension of cardinality $\aleph_1$ that is both non-classical and quasi-minimal. In this extension the closure of every countable set is countable.

\begin{question}\label{q:small}
Does every countable non-classical group have an elementary extension of cardinality $\aleph_1$ that is both non-classical and quasi-minimal and in which the closure of every countable set is countable? Does at least the group $G(\omega)$ constructed here have one?
\end{question}

A related question has been asked before: does every group in a quasiminimal excellent class have to be abelian? These classes were introduced by Zilber. They consist of structures with a pregeometry in which the closures of finite sets are countable and in which there is homogeneity also over countable closed sets. The answer is yes in the locally modular case \cite[p.~10 and Theorem 4.1.8]{HayT}. For our countable groups we know the homogeneity over finite sets, but we have not been able to prove it over infinite closed sets.

\begin{question}
Is there a nonabelian quasi-minimal group of cardinality greater than $\aleph_1$?
\end{question}

For fields more is known. Quasi-minimal fields of cardinality greater than $\aleph_1$ are algebraically closed \cite[Corollary 2.3]{GK}, and so are fields that carry an $\omega$-homogeneous pregeometry \cite[Theorem 1.13]{HLS} and generically stable regular fields \cite[Theorem 5]{GK}.

\begin{question}[{\cite[Question 1.16]{HLS}}]
Are there division rings that carry an $\omega$-homogeneous pregeometry and are not fields?
\end{question}

Our proof uses division rings, but it does not give a homogeneous pregeometry on them.

We searched on 30 December 2026, on arXiv, in archives for papers by AI and on the web. We found no answer by others to these questions, to the three questions in Section~\ref{sec:questions} or to Conjecture 4 of \cite{JZ}, and no example by others of an uncountable non-classical group in which the closures of countable sets are countable. This search was not exhaustive.

\subsection{How the paper is organized}

Section~\ref{sec:quasiminimal} proves Theorem~\ref{thm:extensions}. It uses only basic model theory, and it can be read first. Section~\ref{sec:derivations} introduces the division rings and the closure, with the facts that we take from the literature. In Section~\ref{sec:construction} we state Theorem~\ref{thm:good} on good groups and derive Theorems~\ref{thm:main} and~\ref{thm:chain} from it. A reader who is willing to believe Theorem~\ref{thm:good} can stop there.

Sections~\ref{sec:series} to~\ref{sec:closed} prove Theorem~\ref{thm:good}. They use nothing from Section~\ref{sec:construction}: Section~\ref{sec:series} is based on Section~\ref{sec:derivations}, and each of the later sections uses the one before. Section~\ref{sec:series} contains step \ref{hard:torsion} above and the proof of Theorem~\ref{thm:rigid}. Section~\ref{sec:strong} defines strong subgroups and shows that closed subgroups are strong, and Section~\ref{sec:intersections} is about their intersections with finitely generated subgroups. Section~\ref{sec:amalgams} contains step \ref{hard:li}, and Section~\ref{sec:closed} contains step \ref{hard:fg} and the end of the proof.

\section{Two elementary extensions}\label{sec:quasiminimal}

In this section we prove Theorem~\ref{thm:extensions}. We only use that $G$ is a group with a pregeometry $\cl$ of infinite dimension that has the following property.
\begin{itemize}
\item[(H)] For every finite set $A\subseteq G$ and all $x,y\in G\setminus\cl(A)$, some automorphism of $G$ fixes $A$ pointwise and maps $x$ to $y$.
\end{itemize}
For the quasi-minimal group we also use that $G$ is countable and that the automorphism in (H) can always be chosen in such a way that it preserves $\cl$. All this is true for every countable non-classical group, by Definition~\ref{def:nonclassical}. All formulas are formulas in the language of groups. If $\bar b$ is a finite tuple, then $\cl(\bar b)$ is the closure of the set of its entries.

\subsection{Small and large sets}

We begin with the dichotomy that was explained in Section~\ref{sec:two}.

\begin{lemma}\label{lem:small-large}
Let $G$ be a group and $\cl$ a pregeometry on $G$ of infinite dimension that has property (H).
\begin{enumerate}[label=(\roman*)]
\item\label{sl:subgroup} Every closed subset of $G$ is a subgroup.
\item\label{sl:dichotomy} Let $X$ be the subset of $G$ that is defined by a formula $\varphi(x,\bar b)$ with parameters $\bar b$. Then either $X\subseteq\cl(\bar b)$ or $G\setminus\cl(\bar b)\subseteq X$.
\item\label{sl:product} In \ref{sl:dichotomy}, the second case holds if and only if $XX=G$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first note the following. Let $A$ be a finite subset of $G$, and let $c$ be an element that is fixed by all automorphisms of $G$ that fix $A$ pointwise. Then $c\in\cl(A)$. Indeed, as the dimension is infinite, $G\setminus\cl(A)$ has more than one element, and by (H) none of its elements is fixed by all these automorphisms.

\ref{sl:subgroup} Let $N$ be closed. Every automorphism fixes $1$, and so $1\in\cl(\varnothing)\subseteq N$. If $a,b\in N$, then $ab$ and $a^{-1}$ are fixed by all automorphisms that fix $a$ and $b$. So they lie in $\cl(\{a,b\})\subseteq N$.

\ref{sl:dichotomy} Suppose that $x\in X$ and $y\notin X$ are both outside $\cl(\bar b)$. By (H) some automorphism fixes $\bar b$ and maps $x$ to $y$. But an automorphism that fixes $\bar b$ maps $X$ onto itself. This is a contradiction.

\ref{sl:product} If $X\subseteq\cl(\bar b)$, then $XX\subseteq\cl(\bar b)\ne G$ by \ref{sl:subgroup}. Now let $G\setminus\cl(\bar b)\subseteq X$, and let $g\in G$. Choose an element $t$ outside the closure of $\bar b$ and $g$. Then $t^{-1}g$ is not in $\cl(\bar b)$ either, because otherwise $t=g(t^{-1}g)^{-1}$ would be in the closure of $\bar b$ and $g$. So $t$ and $t^{-1}g$ are in $X$, and $g\in XX$.
\end{proof}

We call the set $X$ \emph{small} in the first case and \emph{large} in the second case. By \ref{sl:product} this depends only on $X$ and not on the choice of the formula and its parameters.

\subsection{A quasi-minimal group}

Let $G$ now be countable, and suppose that the automorphism in (H) can always be chosen in such a way that it preserves $\cl$. We construct an uncountable chain of copies of $G$ in which every group is closed in the next one. Let $\mathcal G$ be the class of all pairs $(M,\cl_M)$ that are isomorphic to $(G,\cl)$. So every member of $\mathcal G$ has the properties of $(G,\cl)$ that we have just listed. By an automorphism of $(M,\cl_M)$ we mean an automorphism of the group $M$ that preserves $\cl_M$.

\begin{lemma}\label{lem:copies}
Let $(M,\cl_M)\in\mathcal G$, and let $N\subseteq M$ be closed and of infinite dimension. Then $N$ with the restriction of $\cl_M$ belongs to $\mathcal G$. Moreover, for every finite tuple $\bar a$ of elements of $N$ there is an isomorphism from $M$ to $N$ that respects the pregeometries and fixes $\bar a$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:small-large}\ref{sl:subgroup} the set $N$ is a subgroup. We construct the isomorphism by a back-and-forth argument. We use finite partial maps $\bar b\mapsto\bar c$ that are restrictions of automorphisms of $(M,\cl_M)$, where $\bar b$ is a tuple in $M$ and $\bar c$ is a tuple in $N$. We start with the identity on $\bar a$. Let $\sigma$ be an automorphism of $(M,\cl_M)$ with $\sigma(\bar b)=\bar c$. Every $c\in N$ is the image of $\sigma^{-1}(c)$, so we can add $c$ to the range. Now let $b\in M$. If $\sigma(b)\in\cl_M(\bar c)$, then $\sigma(b)\in N$, and we can add $b$ to the domain. Otherwise choose $c\in N\setminus\cl_M(\bar c)$, which is possible because $N$ has infinite dimension. Some automorphism $\tau$ of $(M,\cl_M)$ fixes $\bar c$ and maps $\sigma(b)$ to $c$. We extend the partial map by $b\mapsto c$; the result is a restriction of $\tau\sigma$. Since $M$ is countable, we obtain a bijection from $M$ to $N$ in this way. On finite sets it agrees with automorphisms of $(M,\cl_M)$. So it is an isomorphism of groups, and it respects the pregeometries.
\end{proof}

\begin{lemma}
There is a chain $(M_\alpha)_{\alpha<\omega_1}$ of members of $\mathcal G$ with $M_0=G$ such that for all $\alpha<\beta$ the group $M_\alpha$ is a proper closed subgroup of $M_\beta$, and $\cl_{M_\alpha}$ is the restriction of $\cl_{M_\beta}$.
\end{lemma}

\begin{proof}
For a successor step, let $B$ be a basis of $G$ and $b\in B$. Then $N=\cl(B\setminus\{b\})$ is a proper closed subset of infinite dimension. By Lemma~\ref{lem:copies}, $(G,\cl)$ is isomorphic to its proper closed subgroup $N$. So every member of $\mathcal G$ is a proper closed subgroup of another one, and this gives $M_{\alpha+1}$ from $M_\alpha$.

Let $\alpha$ be a countable limit ordinal, and let $M_\alpha$ be the union of the groups $M_\beta$ with $\beta<\alpha$. If $A\subseteq M_\beta$ and $\beta<\gamma<\alpha$, then $\cl_{M_\gamma}(A)=\cl_{M_\beta}(A)$, because $M_\beta$ is closed in $M_\gamma$. So a finite subset of $M_\alpha$ has the same closure in all groups $M_\beta$ that contain it. For an arbitrary set $A\subseteq M_\alpha$ let $\cl_{M_\alpha}(A)$ be the union of these closures of the finite subsets of $A$. If $A\subseteq M_\beta$, then this is $\cl_{M_\beta}(A)$, and so all $M_\beta$ are closed in $M_\alpha$. We have to show that $(M_\alpha,\cl_{M_\alpha})\in\mathcal G$. Again we use a back-and-forth argument, now with finite partial maps from $M_\alpha$ to $M_0$. We consider those maps $\bar b\mapsto\bar c$ that extend to an isomorphism from $M_\beta$ to $M_0$ that respects the pregeometries, for some $\beta<\alpha$ with $\bar b\in M_\beta$. If this holds for $\beta$, then it holds for all $\gamma$ with $\beta<\gamma<\alpha$: by Lemma~\ref{lem:copies} there is an isomorphism from $M_\gamma$ to $M_\beta$ that fixes $\bar b$. So for a given $b\in M_\alpha$ we can assume that $b\in M_\beta$, and we can add $b$ to the domain and any element of $M_0$ to the range. Since $M_\alpha$ and $M_0$ are countable, this leads to an isomorphism of groups that respects the closures of all finite sets, and hence those of all sets.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:extensions}\ref{fo:qm}]
Let $M$ be the union of the groups $M_\alpha$ for $\alpha<\omega_1$. Its cardinality is $\aleph_1$. We define $\cl_M$ as for a countable limit ordinal: the closure of a finite set is formed in any group $M_\alpha$ that contains it, and the closure of an arbitrary set is the union of the closures of its finite subsets. This is a pregeometry, because the axioms concern only finitely many elements at a time, and these lie in one group $M_\alpha$. The closure of every finite set is countable.

If $\alpha<\beta$ and $\bar a$ is a finite tuple in $M_\alpha$, then by Lemma~\ref{lem:copies} there is an isomorphism from $M_\beta$ to $M_\alpha$ that fixes $\bar a$. So $\bar a$ satisfies the same formulas in $M_\alpha$ and in $M_\beta$. Hence $M_\alpha\preceq M_\beta$ for $\alpha<\beta$. By Tarski's theorem on elementary chains, the union $M$ is an elementary extension of each $M_\alpha$, in particular of $G$.

Let $X$ be the subset of $M$ that is defined by a formula $\varphi(x,\bar b)$ with parameters $\bar b$ in $M$. We claim that either $X$ or its complement is contained in $\cl_M(\bar b)$. Otherwise there are $x\in X$ and $y\in M\setminus X$ outside $\cl_M(\bar b)$. Choose $\alpha$ such that $x$, $y$ and $\bar b$ are in $M_\alpha$. Since $M_\alpha\preceq M$, the element $x$ satisfies $\varphi(x,\bar b)$ in $M_\alpha$ and $y$ does not. This contradicts Lemma~\ref{lem:small-large}\ref{sl:dichotomy}, applied to $M_\alpha$. As $\cl_M(\bar b)$ is countable, $M$ is quasi-minimal.
\end{proof}

\subsection{A regular group}\label{sec:regular}

In this subsection we show that the formulas that define large sets make up the generic type of a regular group. We first recall the definitions of Pillay and Tanović \cite{PT} in the form in which they are given in \cite[Definitions 1.1--1.3, 1.7 and 1.10]{GK}, for types that are invariant under all automorphisms. Let $\C$ be a sufficiently saturated group. This means that $\C$ is $\mu$-saturated and strongly $\mu$-homogeneous for an uncountable cardinal $\mu$ that is large enough. The first property says that a set of formulas with fewer than $\mu$ variables and fewer than $\mu$ parameters from $\C$ is satisfied by some tuple in $\C$ if every finite part of it is. The second one says that if two tuples with fewer than $\mu$ entries satisfy the same formulas without parameters, then an automorphism of $\C$ maps one to the other. A \emph{global type} is a complete type over $\C$ in the variable $x$. For a global type $p$ and $B\subseteq\C$ let $p|_B$ be the set of all formulas in $p$ with parameters from $B$. An element $a$ \emph{realizes} $p|_B$ if it satisfies all these formulas, and $p|_B\vdash p|_{B'}$ means that the formulas in $p|_B$ imply those in $p|_{B'}$.

\begin{definition}
Let $p$ be a global type that contains the formula $x\ne c$ for every $c\in\C$ and that is invariant under all automorphisms of $\C$. The pair $(p(x),x=x)$ is \emph{strongly regular} if for every set $B\subseteq\C$ with $\abs B<\mu$ and every $a\in\C$, either $a$ realizes $p|_B$ or $p|_B\vdash p|_{B\cup\{a\}}$. If there is such a type $p$, then the group $\C$ is \emph{regular}, and $p$ is called its \emph{generic type}. There is only one such type \cite[Theorem 1.8(ii)]{GK}; for the groups in this paper, this is also proved in Proposition~\ref{prop:regular}.

The type $p$ is \emph{definable over the empty set} if for every formula $\varphi(x,\bar y)$ without parameters there is a formula $\delta(\bar y)$ without parameters such that, for all $\bar b$ in $\C$, the formula $\varphi(x,\bar b)$ belongs to $p$ if and only if $\C\models\delta(\bar b)$. A \emph{Morley sequence} in $p$ over $\varnothing$ is a sequence $(a_i)_{i<\alpha}$ such that $a_i$ realizes $p|_{\{a_j:j<i\}}$ for all $i$. The type $p$ is \emph{generically stable} if for every formula $\varphi(x)$ with parameters from $\C$ there is a natural number $n$ such that, for every Morley sequence $(a_i)_{i<\omega}$ in $p$ over $\varnothing$, either at most $n$ elements $a_i$ satisfy $\varphi$ or at most $n$ elements $a_i$ satisfy $\neg\varphi$.
\end{definition}

Part \ref{fo:reg} of Theorem~\ref{thm:extensions} is contained in the following proposition. It does not assume that $G$ is countable or that the automorphisms in (H) preserve $\cl$.

\begin{proposition}\label{prop:regular}
Let $G$ be a group and $\cl$ a pregeometry on $G$ of infinite dimension that has property (H). Let $\C$ be a sufficiently saturated elementary extension of $G$, and let $p$ be the set of all formulas $\varphi(x,\bar b)$ with parameters in $\C$ such that every element of $\C$ is the product of two elements that satisfy $\varphi(x,\bar b)$. Then $p$ is a global type that is definable over the empty set, $(p(x),x=x)$ is strongly regular, and $p$ is generically stable. In particular, $\C$ is a regular group, and $p$ is its only generic type.
\end{proposition}

\begin{proof}
For a formula $\varphi(x,\bar y)$ let $\delta_\varphi(\bar y)$ be the formula that says that every element is the product of two elements that satisfy $\varphi(x,\bar y)$. So $\varphi(x,\bar b)\in p$ if and only if $\C\models\delta_\varphi(\bar b)$. For $\bar b$ in $G$, Lemma~\ref{lem:small-large}\ref{sl:product} says that $G\models\delta_\varphi(\bar b)$ if and only if $\varphi(x,\bar b)$ defines a large subset of $G$. The three properties of $p$ are proved by the same method. We show that something is true of all large sets in $G$, we express it by a first-order sentence with the help of the formulas $\delta_\varphi$, and we transfer it to $\C$.

\emph{The set $p$ is a global type, and it is definable over the empty set.} Consider definable subsets of $G$. Exactly one of a set and its complement is large. A large set is not empty. The intersection of two large sets is large, because if $\varphi(x,\bar b)$ and $\psi(x,\bar c)$ define large sets, then all elements outside the closure of $\bar b$ and $\bar c$ lie in both of them. The set $\{c\}$ is small for every $c\in G$, since it is contained in $\cl(\{c\})$. For given formulas $\varphi$ and $\psi$, each of these four statements is a first-order sentence about $\delta_\varphi$, $\delta_{\neg\varphi}$, $\delta_\psi$ and $\delta_{\varphi\wedge\psi}$. So they are true in $\C$ as well. Hence $p$ is consistent and complete, and it contains $x\ne c$ for all $c\in\C$. The formulas $\delta_\varphi$ have no parameters. So $p$ is definable over the empty set, and it is invariant under all automorphisms of $\C$.

\emph{The pair $(p(x),x=x)$ is strongly regular.} Let $B\subseteq\C$ with $\abs B<\mu$, and let $a$ be an element that does not realize $p|_B$. We have to show that $p|_B$ implies every formula in $p$ with parameters from $B\cup\{a\}$. Let $\psi(x,a,\bar b)$ be such a formula, with $\bar b$ in $B$. Since $a$ does not realize $p|_B$, there is a formula $\theta(z,\bar b)$ that is satisfied by $a$ and does not belong to $p$; we may assume that its parameters are the same tuple $\bar b$. Let $\varepsilon(x,\bar y)$ be the formula
\[
\exists z\,\bigl(\theta(z,\bar y)\wedge\delta_\psi(z,\bar y)\wedge\neg\psi(x,z,\bar y)\bigr) .
\]
It collects the exceptions: $x$ satisfies it if $x$ is outside the set defined by $\psi(x,z,\bar y)$ for some $z$ with $\theta(z,\bar y)$ for which this set is large. We claim that in $G$, for every tuple $\bar b$, if $\theta(z,\bar b)$ defines a small set, then so does $\varepsilon(x,\bar b)$. Indeed, then every such $z$ lies in $\cl(\bar b)$, and an element $x$ outside the large set defined by $\psi(x,z,\bar b)$ lies in the closure of $z$ and $\bar b$, which is $\cl(\bar b)$. The claim is the sentence $\forall\bar y\,(\neg\delta_\theta(\bar y)\to\neg\delta_\varepsilon(\bar y))$. So it is true in $\C$, and $\neg\varepsilon(x,\bar b)$ belongs to $p|_B$. If $x$ satisfies $\neg\varepsilon(x,\bar b)$, then it satisfies $\psi(x,a,\bar b)$, because $\theta(a,\bar b)$ and $\delta_\psi(a,\bar b)$ are true. Hence $p|_B\vdash p|_{B\cup\{a\}}$.

\emph{The type $p$ is generically stable.} Let $a_0,a_1,\dots$ be independent elements of $G$. If a formula with parameters from $\{a_j:j<i\}$ belongs to $p$, then it defines a large subset of $G$, and this set contains $a_i$, because $a_i\notin\cl(\{a_j:j<i\})$. So $(a_i)_{i<\omega}$ is a Morley sequence in $p$ over $\varnothing$. As $p$ is invariant, all Morley sequences of the same length in $p$ over $\varnothing$ satisfy the same formulas without parameters.

Let $\varphi(x,\bar y)$ be a formula, and let $n$ be the number of the variables $\bar y$. If $\bar b$ is an $n$-tuple in $G$, then at least one of the $n+1$ independent elements $a_0,\dots,a_n$ lies outside $\cl(\bar b)$, and this element satisfies $\varphi(x,\bar b)$ if and only if $\varphi(x,\bar b)$ defines a large set. So
\[
G\models\forall\bar y\ \bigvee_{i\le n}\bigl(\varphi(a_i,\bar y)\leftrightarrow\delta_\varphi(\bar y)\bigr) .
\]
Hence in $\C$ the same is true for every Morley sequence of length $n+1$ in the place of $a_0,\dots,a_n$. Now let $\bar b$ be an $n$-tuple in $\C$ and $(c_i)_{i<\omega}$ a Morley sequence in $p$ over $\varnothing$. Any $n+1$ of its elements, in their order, form a Morley sequence. So at most $n$ of the elements $c_i$ violate the equivalence $\varphi(c_i,\bar b)\leftrightarrow\delta_\varphi(\bar b)$. If $\varphi(x,\bar b)\in p$, then at most $n$ elements $c_i$ satisfy $\neg\varphi(x,\bar b)$, and otherwise at most $n$ elements $c_i$ satisfy $\varphi(x,\bar b)$. So $p$ is generically stable.

\emph{There is no other generic type.} Let $q$ be any type with the properties of a generic type. We show that $q\subseteq p$; then $q=p$, because $q$ is complete. Let $\varphi(x,\bar b)\in q$ and $g\in\C$. Let $B$ consist of $g$ and the entries of $\bar b$, let $a$ realize $q|_B$, and let $h=a^{-1}g$. If $h$ did not realize $q|_B$, then $q|_B\vdash q|_{B\cup\{h\}}$, and $a$ would satisfy the formula $x\ne gh^{-1}$, which belongs to $q$. But $a=gh^{-1}$. So $a$ and $h$ both satisfy $\varphi(x,\bar b)$, and $g=ah$. As $g$ was arbitrary, $\varphi(x,\bar b)\in p$.
\end{proof}

\begin{remark}\label{rem:PT}
The general form of this proposition is due to Pillay and Tanović \cite[Proposition 4.1 and Theorem 3(ii)]{PT}, and the count of the exceptions is in the proof of their Lemma 4.2. They assume that, for every finite set $B$, the elements outside $\cl(B)$ are \emph{exactly} the realizations of one complete type over $B$. Property (H) does not imply this, because an element of $\cl(B)$ may satisfy the same formulas over $B$ as the elements outside. This happens, for example, for a vector space of infinite dimension over $\QQ(\sqrt2)$ with the linear span over this field as the closure, because the language of groups does not see the multiplication by $\sqrt2$. In a group the product criterion of Lemma~\ref{lem:small-large}\ref{sl:product} makes up for the difference. For quasi-minimal groups, this criterion is well known; see \cite[Section 1]{GK}.
\end{remark}

\begin{remark}\label{rem:cardinals}
Proposition~\ref{prop:regular} also shows that one non-classical group yields non-classical groups in all infinite cardinalities. Let $G$, $\C$ and $p$ be as in the proposition. For $N\preceq\C$ and $A\subseteq N$ let $\cl_p(A)$ be the set of all elements of $N$ that do not realize $p|_A$. This is a pregeometry \cite[Fact 1.5(ii)]{GK}: the equation $\cl_p(\cl_p(A))=\cl_p(A)$ comes from strong regularity, and the exchange property from the count of the exceptions in the last proof. Every automorphism of $N$ preserves $\cl_p$, because $p$ is definable over the empty set, and two elements outside $\cl_p(A)$ satisfy the same formulas over $A$. Now let $\kappa$ be an infinite cardinal, and let $\C$ be large enough for $\kappa$. A standard chain of elementary extensions gives such a group $N$ of cardinality $\kappa$ that contains a Morley sequence of length $\kappa$, and also $G$ if $\kappa\ge\abs G$, and in which, for every finite set, two elements that satisfy the same formulas over this set are mapped to each other by automorphisms that fix it pointwise. If $G$ is not abelian, then $N$ is non-classical. If $\kappa^{<\nu}=\kappa$ for a regular uncountable cardinal $\nu$, for example if $\kappa=2^\lambda$ and $\nu=\lambda^+$ for an infinite cardinal $\lambda$, then in the same way one can make $N$ also $\nu$-saturated and strongly $\nu$-homogeneous. So some sufficiently saturated elementary extensions of $G$ are themselves non-classical. We do not use this, because the construction in Section~\ref{sec:construction} gives groups of all infinite cardinalities at once.
\end{remark}

\section{Division rings, derivations and the closure}\label{sec:derivations}

In this section we define the closure operator. It is defined for every locally indicable group, by means of derivations into a division ring that belongs to the group. We begin with some words on groups that act on trees, because all our groups are built by gluing along trees. These facts are used from Lemma~\ref{lem:V-amalgam} on, and a reader can come back to them then.

\subsection{Groups acting on trees}\label{sec:trees}

We recall what we need from the theory of Bass and Serre; see \cite[Chapter~I, Sections 4 and 5]{Se}. A \emph{graph of groups} on a connected graph $\Gamma$ consists of a group $G_v$ for every vertex $v$, a group $G_e$ for every edge $e$, and embeddings of $G_e$ into the groups at the two ends of $e$. Its \emph{fundamental group} is defined as follows. We choose a direction for every edge. The generators are the elements of the groups $G_v$ and one element $t_e$ for every edge $e$. Besides the relations of the groups $G_v$ there are the relations $t_egt_e^{-1}=g'$ for every edge $e$, where $g$ and $g'$ are the images of an element of $G_e$ in the groups at the end and at the beginning of $e$, and the relations $t_e=1$ for all edges $e$ of a maximal subtree of $\Gamma$. Up to isomorphism, the choices do not matter. The groups $G_v$ embed into the fundamental group. We need three cases.
\begin{itemize}
\item If $\Gamma$ is a tree, then the fundamental group is generated by the groups $G_v$, and for every edge $e$ the two images of $G_e$ are identified. We call it the \emph{tree product} of the groups $G_v$ along the groups $G_e$. For a tree with one edge it is the \emph{amalgam} $G_1*_UG_2$, and for a finite tree it arises by successive amalgamation.
\item If $\Gamma$ has one vertex and one edge, then the fundamental group is called an \emph{HNN extension}. If the group of the edge is trivial, it is the free product of $G_v$ and an infinite cyclic group.
\item If all groups $G_e$ are trivial, then the fundamental group is the free product of the groups $G_v$ and a free group. The rank of the free group is the number of edges outside a maximal subtree. This number is the first Betti number $b_1(\Gamma)$ of the graph.
\end{itemize}

The normal form theorem \cite[Chapter~I, Theorem~11]{Se} describes when a product of elements of the groups $G_v$ is trivial. It has the following consequence for tree products. Let $H_v\le G_v$ and $H_e\le G_e$ be subgroups, for all vertices $v$ and edges $e$ of a tree, such that $H_e=H_v\cap G_e$ whenever $v$ is an end of $e$. Then the tree product of the groups $H_v$ along the groups $H_e$ embeds into the tree product of the groups $G_v$ along the groups $G_e$, because reduced words are mapped to reduced words.

Now let a group $L$ act on a tree $\T$. We always suppose that no element of $L$ exchanges the two ends of an edge. Then $L$ is the fundamental group of a graph of groups on the quotient graph $L\backslash\T$, and the groups in it are the stabilizers in $L$ of representatives of the vertices and edges \cite[Chapter~I, Theorem~13]{Se}. In particular, a group that acts freely on a tree is free. Conversely, the fundamental group of a graph of groups acts in this way on a tree, its \emph{Bass--Serre tree} \cite[Chapter~I, Theorem~12]{Se}. For an amalgam $K=G_1*_UG_2$, the vertices of this tree are the cosets $kG_1$ and $kG_2$ with $k\in K$, the edges are the cosets $kU$, the edge $kU$ connects $kG_1$ and $kG_2$, and $K$ acts by multiplication from the left. So the stabilizers of the vertices are the conjugates of $G_1$ and $G_2$, and the stabilizers of the edges are the conjugates of $U$. For a free product $T=F*\gen t$ with $\gen t$ infinite cyclic we shall use the tree that belongs to $T$ as an HNN extension of $F$. Its vertices are the cosets $uF$ with $u\in T$, its edges are the elements $u$ of $T$, and the edge $u$ goes from $uF$ to $utF$.

\subsection{The division ring of a locally indicable group}\label{sec:hughes}

Recall that a group is \emph{locally indicable} if every nontrivial finitely generated subgroup of it has an infinite cyclic quotient. Such a group is torsion-free. For a group $G$ we write $R_G=\QQ[G]$. The following fact is the reason why locally indicable groups play a special role.

\begin{fact}[Hughes; Jaikin-Zapirain and López-Álvarez]\label{fact:hughes}
Let $G$ be a locally indicable group. There is a division ring $D_G$ that contains $R_G$, that is generated by $R_G$ as a division ring, and that has the following property. If $H$ is a finitely generated subgroup of $G$ and $N$ is a normal subgroup of $H$ such that $H/N$ is infinite cyclic and generated by $tN$, then the powers of $t$ are left linearly independent over the division subring of $D_G$ that is generated by $R_N$. If $D$ and $D'$ are two such division rings, then there is a unique isomorphism $D\to D'$ that is the identity on $R_G$.
\end{fact}

The existence is \cite[Corollary 6.3]{JL}. That $D$ and $D'$ are isomorphic over $R_G$ is a theorem of Hughes; see \cite[Theorem 5.2]{JL}. Neither statement assumes that $G$ is countable. The isomorphism is unique because $R_G$ generates $D$. One calls $D_G$ the \emph{Hughes-free} division ring of $R_G$. For example, if $G$ is infinite cyclic and generated by $t$, then $R_G=\QQ[t,t^{-1}]$, and $D_G$ is the field $\QQ(t)$ of rational functions.

The uniqueness has two consequences that we use all the time. First, let $U$ be a subgroup of $G$. The division subring of $D_G$ that is generated by $R_U$ has the property in Fact~\ref{fact:hughes} for $U$, and we identify it with $D_U$. Secondly, every isomorphism of groups $G\to G'$ extends to a unique isomorphism $D_G\to D_{G'}$.

\subsection{Derivations and the closure}

Let $G$ be a locally indicable group, and let $I_G$ be the augmentation ideal of $R_G$, that is, the kernel of the ring homomorphism $R_G\to\QQ$ that maps all elements of $G$ to $1$. We consider the left vector space
\[
V_G=D_G\otimes_{R_G}I_G
\]
over $D_G$ and the map $d_G:G\to V_G$ with $d_G(g)=1\otimes(g-1)$. From $gh-1=(g-1)+g(h-1)$ we obtain the product rule
\begin{equation}\label{eq:derivation}
d_G(gh)=d_G(g)+g\,d_G(h) .
\end{equation}
A map $\delta$ from $G$ to a $D_G$-space $W$ is called a \emph{derivation} if \eqref{eq:derivation} holds for $\delta$ in place of $d_G$. All derivations come from $d_G$. Indeed, the elements $g-1$ with $g\ne1$ form a basis of the vector space $I_G$. Hence the derivations $\delta:G\to W$ are the maps $g\mapsto f(g-1)$ with an $R_G$-linear map $f:I_G\to W$, and these are the maps $f\circ d_G$ with a $D_G$-linear map $f:V_G\to W$. In particular, $V_G$ is spanned by $d_G(G)$.

\begin{definition}\label{def:closure}
For $A\subseteq G$ let $\cl_G(A)$ be the set of all $g\in G$ such that $d_G(g)$ lies in the $D_G$-subspace of $V_G$ that is spanned by $d_G(A)$. A set $A$ is \emph{closed in $G$} if $\cl_G(A)=A$. For a subgroup $H$ of $G$ we say that \emph{the closure of $G$ extends the closure of $H$} if $\cl_G(A)\cap H=\cl_H(A)$ for all $A\subseteq H$.
\end{definition}

So $g\in\cl_G(A)$ if and only if every derivation that vanishes on $A$ vanishes at $g$. We shall often use the last notion of the definition. It says that elements of $H$ that are independent in $H$ remain independent in $G$. This is not automatic: in the free group on $a$ and $b$, the subgroup generated by $a^2$, $b$ and $aba^{-1}$ is free of rank $3$, but the dimension of the whole group is only $2$.

\begin{lemma}\label{lem:closure}
Let $G$ be a locally indicable group.
\begin{enumerate}[label=(\roman*)]
\item\label{cl:pre} $\cl_G$ is a pregeometry on $G$ with $\cl_G(\varnothing)=\{1\}$, and its dimension is $\dim_{D_G}V_G$. Every closed set is a subgroup.
\item\label{cl:iso} Every isomorphism $\sigma:G\to G'$ maps $\cl_G(A)$ onto $\cl_{G'}(\sigma(A))$. In particular, every automorphism of $G$ preserves $\cl_G$.
\item\label{cl:sub} Let $H\le G$ and $A\subseteq H$. Then $\cl_H(A)\subseteq\cl_G(A)$. If $F$ is closed in $G$, then $F\cap H$ is closed in $H$.
\item\label{cl:ext} Let $H\le G$. The closure of $G$ extends the closure of $H$ if and only if the natural map $D_G\otimes_{D_H}V_H\to V_G$ is injective.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{cl:pre} The closure of $A$ is the preimage under $d_G$ of the span of $d_G(A)$. Hence $\cl_G$ is a pregeometry. Its dimension is that of $V_G$, because $d_G(G)$ spans $V_G$. By \eqref{eq:derivation} we have $d_G(g^{-1})=-g^{-1}d_G(g)$, and so closed sets are subgroups. The inclusion $I_G\subseteq D_G$ induces a linear map $V_G\to D_G$ that sends $d_G(g)$ to $g-1$. So $d_G(g)=0$ only for $g=1$.

\ref{cl:iso} The isomorphism $\sigma$ extends to the division rings, and so it induces a bijection $V_G\to V_{G'}$ that maps $d_G(g)$ to $d_{G'}(\sigma(g))$ and subspaces to subspaces.

\ref{cl:sub} The map $V_H\to V_G$ with $d_H(h)\mapsto d_G(h)$ is $D_H$-linear. This gives the first statement. The second one follows, because $\cl_H(F\cap H)\subseteq\cl_G(F)\cap H=F\cap H$.

\ref{cl:ext} Since $V_H$ is spanned by $d_H(H)$, it has a basis $d_H(B)$ with $B\subseteq H$. The map in question is injective if and only if the elements $d_G(b)$ with $b\in B$ are linearly independent, that is, if and only if $B$ is independent for $\cl_G$. If $\cl_G(A)\cap H=\cl_H(A)$ for all $A\subseteq H$, then this is so, because $B$ is independent for $\cl_H$. Conversely, let the map be injective. If $h\in H$ and $d_G(h)$ is in the span of $d_G(A)$, then $1\otimes d_H(h)$ is in the span of the elements $1\otimes d_H(a)$ with $a\in A$. So $d_H(h)$ is in the $D_H$-span of $d_H(A)$, because a system of linear equations over $D_H$ that is solvable over $D_G$ is solvable over $D_H$.
\end{proof}

If the condition in \ref{cl:ext} holds, then $H$ is called \emph{$L^2$-independent} in $G$ in \cite{AJZ} and \cite{JZ}.

For groups that are glued from smaller groups, one can compute $V_G$ from the parts.

\begin{lemma}\label{lem:V-amalgam}
Let $G=G_1*_UG_2$ be a locally indicable group. Then $V_G$ is the quotient of $(D_G\otimes_{D_{G_1}}V_{G_1})\oplus(D_G\otimes_{D_{G_2}}V_{G_2})$ by the subspace that is spanned by the elements $(d_{G_1}(u),-d_{G_2}(u))$ with $u\in U$. In particular, if $U=1$, then $V_G$ is the direct sum of $D_G\otimes_{D_{G_1}}V_{G_1}$ and $D_G\otimes_{D_{G_2}}V_{G_2}$. If $G$ is a free group with basis $S$, then the elements $d_G(s)$ with $s\in S$ form a basis of $V_G$.
\end{lemma}

\begin{proof}
Let $W$ be a $D_G$-space. A map $\delta:G\to W$ is a derivation if and only if $g\mapsto(\delta(g),g)$ is a homomorphism from $G$ to the semidirect product $W\rtimes G$. So a derivation on $G$ is the same as a pair of derivations on $G_1$ and $G_2$ that agree on $U$, and a derivation on a free group is given by its values on a basis, which are arbitrary. Hence both sides have the same linear maps to every $W$.
\end{proof}

The same argument applies to free products of any number of groups and to all tree products.

\section{The construction}\label{sec:construction}

In this section we construct the groups $G(S)$ and prove Theorems~\ref{thm:main} and~\ref{thm:chain}. The algebra that the construction needs is collected in one theorem, which is proved in the second half of the paper. We first study the gluing for finitely generated groups and finite trees, then for unions of such groups and infinite trees.

\subsection{Good groups}

We shall define two technical notions. A \emph{good} group is a finitely generated locally indicable group that satisfies three conditions (Definition~\ref{def:good}). The first two are statements about the homology of the group and about its division ring, and the third one says that all closed subgroups are finitely generated. For subgroups of such groups we also define what it means to be \emph{strong} (Definition~\ref{def:strong}). In this section we use that good groups are finitely generated and locally indicable, and otherwise nothing about these notions except the following theorem.

\begin{theorem}\label{thm:good}\leavevmode
\begin{enumerate}[label=(\roman*)]
\item\label{good:free} Finitely generated free groups are good.
\item\label{good:closed} Let $F$ be a closed subgroup of a good group $G$. Then $F$ is finitely generated and strong in $G$. If $x\in G\setminus F$, then the subgroup $T$ that is generated by $F$ and $x$ is the free product $F*\gen x$, with $\gen x$ infinite cyclic, and $T$ is strong in $G$, too.
\item\label{good:ext} Let $U$ be a strong subgroup of a good group $G$, and let $Y$ be any subgroup of $G$. Then the closure of $Y$ extends the closure of $Y\cap U$. In particular, the closure of $G$ extends the closure of $U$.
\item\label{good:trees} Let $\Delta$ be a finite tree. Let every vertex $v$ of $\Delta$ carry a good group $G_v$, and every edge $e$ a finitely generated group $T_e$ that is embedded as a strong subgroup in the groups at both ends of $e$. Then the tree product $K$ of the groups $G_v$ along the groups $T_e$ is good. If $\Delta_0$ is a subtree of $\Delta$, then the tree product over $\Delta_0$ is strong in $K$. In particular, all groups $G_v$ are strong in $K$.
\end{enumerate}
\end{theorem}

\subsection{Finite trees}

Let $G$ be a good group. A \emph{gluing plan} for $G$ is a finite tree $\Delta$ with oriented edges, together with a finite set $A_e\subseteq G$ and two elements $x_e,y_e\in G\setminus\cl_G(A_e)$ for every edge $e$ of $\Delta$. We define a group $K(G,\Delta)$ as follows. It is generated by copies $G_v=\{g_v:g\in G\}$ of $G$, one for every vertex $v$ of $\Delta$. The relations are those of the groups $G_v$ and, for every edge $e$ from $v$ to $w$,
\[
f_v=f_w\quad\text{for all }f\in\cl_G(A_e),\qquad\text{and}\qquad(y_e)_v=(x_e)_w .
\]
Let $F_e=\cl_G(A_e)$. By Theorem~\ref{thm:good}\ref{good:closed} this group is finitely generated, and the subgroups of $G$ that are generated by $F_e$ and $y_e$ and by $F_e$ and $x_e$ are strong, and they are the free products $F_e*\gen{y_e}$ and $F_e*\gen{x_e}$. So there is an isomorphism between them that is the identity on $F_e$ and maps $y_e$ to $x_e$, and $K(G,\Delta)$ is a tree product as in Theorem~\ref{thm:good}\ref{good:trees}. It is good, and the groups $G_v$ embed as strong subgroups.

Now let $G\le G'$ be good groups such that the closure of $G'$ extends the closure of $G$. Then a gluing plan for $G$ is also one for $G'$, because $\cl_{G'}(A_e)\cap G=\cl_G(A_e)$. The inclusion $G\to G'$ induces a homomorphism $K(G,\Delta)\to K(G',\Delta)$. We show that this is an embedding and that the closure of $K(G',\Delta)$ extends that of $K(G,\Delta)$. The point is that the edge groups grow when $G$ is replaced by $G'$, because closures are now taken in $G'$. The next lemma says that they do not grow inside $G$.

\begin{lemma}\label{lem:stages}
Let $G\le G'$ be good groups such that the closure of $G'$ extends the closure of $G$. Let $A\subseteq G$, $F=\cl_G(A)$, $F'=\cl_{G'}(A)$ and $x\in G\setminus F$. Then $G\cap\gen{F',x}=\gen{F,x}$.
\end{lemma}

\begin{proof}
Let $T=\gen{F,x}$, $T'=\gen{F',x}$ and $E=G\cap T'$. So $T\le E$, and we have to show that $E=T$. By Theorem~\ref{thm:good}\ref{good:closed}, $T=F*\gen x$ and $T'=F'*\gen x$, and $T'$ is strong in $G'$. We compute $V_E$ in two ways.

By Theorem~\ref{thm:good}\ref{good:ext}, with $G'$, $T'$ and $G$ in the place of $G$, $U$ and $Y$, the closure of $G$ extends the closure of $E$. So the closure of $G'$ extends the closure of $E$ as well. As $E\subseteq T'\subseteq\cl_{G'}(A\cup\{x\})$, it follows that $E=\cl_E(A\cup\{x\})$. So $V_E$ is spanned by $d_E(A)$ and $d_E(x)$.

On the other hand, $E$ is a subgroup of $T'=F'*\gen x$. It acts on the tree that belongs to $T'$ as an HNN extension of $F'$; see Section~\ref{sec:trees}. The stabilizer of the vertex $F'$ in $E$ is $E\cap F'=G\cap F'=F$. The edge from $F'$ to $xF'$ becomes a loop in the quotient graph, because $x\in E$. So the quotient graph has a subgraph that consists of one vertex with the group $F$ and one loop, and the fundamental group of this subgraph is $F*\gen x=T$. As all edge groups are trivial, $E=T*E'$ for some subgroup $E'$. By Lemma~\ref{lem:V-amalgam}, $V_E$ is the direct sum of $D_E\otimes_{D_T}V_T$ and $D_E\otimes_{D_{E'}}V_{E'}$. The first summand contains $d_E(A)$ and $d_E(x)$. So $V_{E'}=0$, hence $E'=1$ and $E=T$.
\end{proof}

\begin{lemma}\label{lem:K}
Let $\Delta$ be a gluing plan for the good group $G$.
\begin{enumerate}[label=(\roman*)]
\item\label{K:tree} If $\Delta_0$ is a subtree of $\Delta$, then $K(G,\Delta_0)\to K(G,\Delta)$ is injective, and the closure of $K(G,\Delta)$ extends the closure of $K(G,\Delta_0)$.
\item\label{K:group} If $G'\ge G$ is a good group whose closure extends the closure of $G$, then $K(G,\Delta)\to K(G',\Delta)$ is injective, and the closure of $K(G',\Delta)$ extends the closure of $K(G,\Delta)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{K:tree} This is Theorem~\ref{thm:good}\ref{good:trees} together with \ref{good:ext}.

\ref{K:group} Let $K=K(G,\Delta)$ and $K'=K(G',\Delta)$. The injectivity will follow from the normal form theorem. For the closure we shall compare $V_K$ with $V_{K'}$. The point is that they are quotients by the same finitely many relations. For an edge $e$ let $T_e$ be the group $\gen{\cl_G(A_e),y_e}$ or $\gen{\cl_G(A_e),x_e}$ at one of its ends, and let $T'_e$ be the corresponding subgroup of $G'$. By Lemma~\ref{lem:stages}, $G\cap T'_e=T_e$. So $K\to K'$ is injective by the consequence of the normal form theorem in Section~\ref{sec:trees}.

For the closure we compare $V_K$ and $V_{K'}$. By Lemma~\ref{lem:V-amalgam}, or rather its version for tree products, $V_K$ is the quotient of $\bigoplus_vD_K\otimes_{D_{G_v}}V_{G_v}$ by the subspace $N$ that is spanned by the elements $d_{G_v}(u)-d_{G_w}(u)$, for all edges $e$ with the ends $v$ and $w$ and all elements $u$ of the edge group. We claim that $N$ is already spanned by finitely many of these elements, namely
\begin{equation}\label{eq:few}
d_{G_v}(a_v)-d_{G_w}(a_w)\quad(a\in A_e)\qquad\text{and}\qquad d_{G_v}((y_e)_v)-d_{G_w}((x_e)_w)
\end{equation}
for the edges $e$ from $v$ to $w$. Indeed, let $F_e=\cl_G(A_e)$. By Theorem~\ref{thm:good} the group $F_e$ is strong in $G$, and the closure of $G$ extends that of $F_e$. So $F_e$ is the closure of $A_e$ in $F_e$, and $V_{F_e}$ is spanned by $d_{F_e}(A_e)$. If $f\in F_e$ and $d_{F_e}(f)=\sum_{a\in A_e}c_a\,d_{F_e}(a)$ with $c_a\in D_{F_e}$, then the same formula with the same coefficients holds for the images in $V_{G_v}$ and in $V_{G_w}$, because the two copies of $F_e$ are identified in $K$. So $d_{G_v}(f_v)-d_{G_w}(f_w)$ is a linear combination of the elements \eqref{eq:few}. By Lemma~\ref{lem:V-amalgam}, $V_{T_e}$ is spanned by $d_{T_e}(F_e)$ and the image of the free generator, and the claim follows.

In the same way, $V_{K'}$ is the quotient of $\bigoplus_vD_{K'}\otimes_{D_{G'_v}}V_{G'_v}$ by the subspace $N'$ that is spanned by the elements \eqref{eq:few}, formed in $K'$. The natural map
\[
\bigoplus_vD_{K'}\otimes_{D_{G_v}}V_{G_v}\longrightarrow\bigoplus_vD_{K'}\otimes_{D_{G'_v}}V_{G'_v}
\]
is injective, because the closure of $G'$ extends that of $G$. It maps the subspace spanned by the elements \eqref{eq:few} onto $N'$. So it induces an injective map on the quotients, and this is the map $D_{K'}\otimes_{D_K}V_K\to V_{K'}$. Now Lemma~\ref{lem:closure}\ref{cl:ext} applies.
\end{proof}

\subsection{Unions of good groups and infinite trees}

Let $\mathcal Q$ be the class of all groups $Q$ for which there are a directed set $I$ and good subgroups $G_i$ of $Q$, for $i\in I$, with the following properties: $Q$ is the union of the groups $G_i$, and if $i\le j$, then $G_i\le G_j$ and the closure of $G_j$ extends the closure of $G_i$. Such a group $Q$ is locally indicable. Moreover, the closure of $Q$ extends the closure of every $G_i$. Indeed, $D_Q$, $R_Q$ and $I_Q$ are the unions of the $D_{G_j}$, the $R_{G_j}$ and the $I_{G_j}$, and so $V_Q$ is the direct limit of the spaces $V_{G_j}$. Hence every linear relation between elements of $d_Q(G_i)$ holds already in $V_{G_j}$ for some $j\ge i$.

Free groups belong to $\mathcal Q$. Indeed, the finite subsets of a basis generate good groups by Theorem~\ref{thm:good}\ref{good:free}, and the closure of a free group extends the closure of its free factors by Lemma~\ref{lem:V-amalgam}.

For $Q\in\mathcal Q$ let $\Lambda_Q$ be the set of all triples $\lambda=(A,x,y)$ with a finite set $A\subseteq Q$ and elements $x,y\in Q\setminus\cl_Q(A)$. Every triple asks for an automorphism that fixes $A$ pointwise and maps $x$ to $y$. Let $\Phi_Q$ be the free group with basis $\Lambda_Q$. Its Cayley graph is a tree, with an edge from $u$ to $u\lambda$ for all $u\in\Phi_Q$ and $\lambda\in\Lambda_Q$. Let $Q^+$ be the group that is generated by copies $Q_u=\{q_u:q\in Q\}$ of $Q$, for $u\in\Phi_Q$, with the relations of these groups and the relations
\begin{equation}\label{eq:Qplus}
f_u=f_{u\lambda}\quad\text{for all }f\in\cl_Q(A),\qquad\text{and}\qquad y_u=x_{u\lambda}
\end{equation}
for all $u\in\Phi_Q$ and $\lambda=(A,x,y)\in\Lambda_Q$.

\begin{proposition}\label{prop:Qplus}
Let $Q\in\mathcal Q$.
\begin{enumerate}[label=(\roman*)]
\item\label{Q:ext} The group $Q^+$ belongs to $\mathcal Q$. The map $q\mapsto q_1$ from $Q$ to $Q^+$ is injective. If we regard it as an inclusion, then the closure of $Q^+$ extends the closure of $Q$.
\item\label{Q:aut} Every automorphism of $Q$ extends to an automorphism of $Q^+$.
\item\label{Q:hom} If $A\subseteq Q$ is finite and $x,y\in Q\setminus\cl_Q(A)$, then some automorphism of $Q^+$ fixes $A$ pointwise and maps $x$ to $y$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{Q:ext} Let $I$ and the groups $G_i$ be as in the definition of $\mathcal Q$. We consider the pairs $(i,\Delta)$ where $\Delta$ is a finite subtree of the Cayley tree such that $G_i$ contains $A\cup\{x,y\}$ for every triple $(A,x,y)$ that labels an edge of $\Delta$. Since $\cl_{G_i}(A)=\cl_Q(A)\cap G_i$, these labels make $\Delta$ a gluing plan for $G_i$. We order the pairs by $(i,\Delta)\le(j,\Delta')$ if $i\le j$ and $\Delta\subseteq\Delta'$. They form a directed set, since any finitely many elements of $Q$ lie in some $G_j$ with a large $j$. If $(i,\Delta)\le(j,\Delta')$, then by Lemma~\ref{lem:K} the homomorphisms
\[
K(G_i,\Delta)\longrightarrow K(G_j,\Delta)\longrightarrow K(G_j,\Delta')
\]
are injective, and at each step the closure of the larger group extends that of the smaller one. The generators and relations of $Q^+$ are those of the groups $K(G_i,\Delta)$ taken together, because $\cl_Q(A)$ is the union of the sets $\cl_{G_i}(A)$. So $Q^+$ is the direct limit of the groups $K(G_i,\Delta)$. They are good, and we can regard them as subgroups of $Q^+$. So $Q^+\in\mathcal Q$. For the tree $\Delta$ that consists of the vertex $1$ alone, $K(G_i,\Delta)=G_i$. Hence $q\mapsto q_1$ is injective, and the closure of $Q^+$ extends the closure of every $G_i$, and so that of $Q$.

\ref{Q:aut} Let $\sigma$ be an automorphism of $Q$. By Lemma~\ref{lem:closure}\ref{cl:iso} it preserves $\cl_Q$, and so $(A,x,y)\mapsto(\sigma(A),\sigma(x),\sigma(y))$ is a permutation of $\Lambda_Q$. Let $\hat\sigma$ be the automorphism of $\Phi_Q$ that extends it. Then $q_u\mapsto\sigma(q)_{\hat\sigma(u)}$ respects the relations of $Q^+$, and it defines an automorphism of $Q^+$ with the inverse that belongs to $\sigma^{-1}$. It maps $q_1$ to $\sigma(q)_1$.

\ref{Q:hom} Let $\lambda=(A,x,y)$. The left multiplication by $\lambda$ on $\Phi_Q$ preserves the edges of the Cayley tree and their labels. So $q_u\mapsto q_{\lambda u}$ defines an automorphism of $Q^+$. It maps $x_1$ to $x_\lambda$, and $x_\lambda=y_1$ by \eqref{eq:Qplus} with $u=1$. For $a\in A$ it maps $a_1$ to $a_\lambda=a_1$.
\end{proof}

\subsection{Homogeneous groups}

For a set $S$ let $Q_0(S)$ be the free group with basis $S$, and let $Q_{n+1}(S)=Q_n(S)^+$ for $n<\omega$. We regard $Q_n(S)$ as a subgroup of $Q_{n+1}(S)$ by means of the map $q\mapsto q_1$, and we define $G(S)$ as the union of the groups $Q_n(S)$. We are interested in infinite sets $S$, but the definition makes sense for all sets. For example, $G(\varnothing)=1$.

By Proposition~\ref{prop:Qplus} all $Q_n(S)$ belong to $\mathcal Q$, and the closure of $Q_{n+1}(S)$ extends that of $Q_n(S)$. So $G(S)$ is locally indicable, and as in the last subsection we see that the closure of $G(S)$ extends that of every $Q_n(S)$. Theorem~\ref{thm:main} is contained in the following theorem.

\begin{theorem}\label{thm:GS}
Let $S$ be an infinite set, $G=G(S)$ and $\cl=\cl_G$. Then $G$ is a nonabelian locally indicable group of cardinality $\abs S$, the set $S$ is independent, the pregeometry $\cl$ has dimension $\abs S$, and the properties \ref{main:hom}, \ref{main:inv} and \ref{main:conj} of Theorem~\ref{thm:main} hold.
\end{theorem}

\begin{proof}
We write $Q_n$ for $Q_n(S)$. The group $G$ is not abelian, since it contains $Q_0$. All $Q_n$ have cardinality $\abs S$, because an infinite set has as many finite subsets as elements, and so $\abs G=\abs S$. The set $S$ is independent for $\cl_{Q_0}$ by Lemma~\ref{lem:V-amalgam}, and so it is independent for $\cl$. Hence the dimension of $\cl$ is $\abs S$. By Lemma~\ref{lem:closure}, $\cl$ is a pregeometry with $\cl(\varnothing)=\{1\}$, and all automorphisms of $G$ preserve it. This is \ref{main:inv} and the first statement of \ref{main:conj}.

To prove \ref{main:hom}, let $A\subseteq G$ be finite and $x,y\in G\setminus\cl(A)$. There is $n$ with $A\cup\{x,y\}\subseteq Q_n$. We have $x,y\notin\cl_{Q_n}(A)$. By Proposition~\ref{prop:Qplus}\ref{Q:hom} there is an automorphism of $Q_{n+1}$ that fixes $A$ pointwise and maps $x$ to $y$. By Proposition~\ref{prop:Qplus}\ref{Q:aut} we can extend it successively to $Q_{n+2}$, $Q_{n+3}$ and so on, and the union is an automorphism of $G$.

It remains to show that any two nontrivial elements of $G$ are conjugate. Let $a\ne1$ and $z\notin\cl(\{a\})$. We claim that $zaz^{-1}\notin\cl(\{a\})$. By the product rule,
\[
d_G(zaz^{-1})=(1-zaz^{-1})\,d_G(z)+z\,d_G(a) ,
\]
and $1-zaz^{-1}$ is not $0$, so it is invertible in $D_G$. If $zaz^{-1}$ were in $\cl(\{a\})$, then $d_G(z)$ would be in the span of $d_G(a)$, and $z$ in $\cl(\{a\})$. This proves the claim. Now let $w$ be any element outside $\cl(\{a\})$. By \ref{main:hom} some automorphism fixes $a$ and maps $zaz^{-1}$ to $w$. It maps conjugates of $a$ to conjugates of $a$, so $w$ is a conjugate of $a$. Finally, let $a$ and $b$ be two nontrivial elements. An element outside $\cl(\{a,b\})$ is conjugate to both of them.

So $G$ is simple. It is torsion-free, because it is locally indicable. If $a\in G$ and $m\ge1$, then $a$ is conjugate to $a^m$, and so $a$ has an $m$-th root. Hence $G$ is divisible.
\end{proof}

\subsection{Elementary extensions, and two uncountable models}

We now vary the set $S$. The construction $Q\mapsto Q^+$ respects inclusions, if the closures fit together.

\begin{lemma}\label{lem:functor}
Let $Q\le Q'$ be groups in $\mathcal Q$ such that the closure of $Q'$ extends the closure of $Q$. Then $\Lambda_Q\subseteq\Lambda_{Q'}$, and $q_u\mapsto q_u$ defines an embedding of $Q^+$ into $Q'^+$. The closure of $Q'^+$ extends the closure of $Q^+$.
\end{lemma}

\begin{proof}
If $(A,x,y)\in\Lambda_Q$, then $x,y\notin\cl_{Q'}(A)$, because $\cl_{Q'}(A)\cap Q=\cl_Q(A)$. So $\Lambda_Q\subseteq\Lambda_{Q'}$, and the Cayley tree of $\Phi_Q$ is a subtree of that of $\Phi_{Q'}$, with the same labels. As $\cl_Q(A)\subseteq\cl_{Q'}(A)$, the relations of $Q^+$ hold in $Q'^+$. So there is a homomorphism $Q^+\to Q'^+$ as described.

Let the groups $G_i$ and $G'_j$ be as in the definition of $\mathcal Q$, for $Q$ and for $Q'$. We have seen that $Q^+$ is the directed union of groups $K(G_i,\Delta)$. Consider one of them. Since $G_i$ is finitely generated, there is $j$ with $G_i\le G'_j$. The closure of $G'_j$ extends that of $G_i$: for $A\subseteq G_i$ we have $\cl_{G'_j}(A)\cap G_i=\cl_{Q'}(A)\cap G_i=\cl_Q(A)\cap G_i=\cl_{G_i}(A)$. By Lemma~\ref{lem:K}\ref{K:group} the homomorphism $K(G_i,\Delta)\to K(G'_j,\Delta)$ is injective, and the closure of the second group extends that of the first. The second group is one of those whose directed union is $Q'^+$. So $Q^+\to Q'^+$ is injective on $K(G_i,\Delta)$, and the closure of $Q'^+$ extends that of $K(G_i,\Delta)$. As this holds for all pairs $(i,\Delta)$, and every element of a closure lies in the closure of a finite set, the lemma follows.
\end{proof}

Let $S\subseteq T$ be sets. By Lemma~\ref{lem:V-amalgam} the closure of $Q_0(T)$ extends that of $Q_0(S)$, and by Lemma~\ref{lem:functor} and induction we may regard $Q_n(S)$ as a subgroup of $Q_n(T)$ for all $n$. These inclusions are compatible with the inclusions of $Q_n$ in $Q_{n+1}$. So $G(S)\le G(T)$, and this is the inclusion in Theorem~\ref{thm:chain}. It is natural in the following sense. Every permutation $\pi$ of $T$ induces an automorphism $\pi_*$ of $G(T)$ that maps $G(S)$ onto $G(\pi(S))$. If $\pi$ fixes all elements of $S$, then $\pi_*$ fixes all elements of $G(S)$. This is clear for the free groups $Q_0$, and it passes from $Q_n$ to $Q_{n+1}$, because $\pi_*(q_u)=\pi_*(q)_{\hat\pi(u)}$, where $\hat\pi$ comes from the action of $\pi_*$ on the triples in $\Lambda_{Q_n(T)}$.

\begin{lemma}\label{lem:support}
Every element of $G(T)$ lies in $G(B)$ for some finite set $B\subseteq T$.
\end{lemma}

\begin{proof}
We show by induction on $n$ that every element of $Q_n(T)$ lies in $Q_n(B)$ for some finite set $B\subseteq T$. For $n=0$ this is clear. Every element of $Q_{n+1}(T)$ is a product of finitely many elements $q_u$ with $q\in Q_n(T)$, and $u$ is a word in finitely many triples $(A,x,y)\in\Lambda_{Q_n(T)}$. By induction there is a finite set $B\subseteq T$ such that all these elements $q$ and all elements of these sets $A\cup\{x,y\}$ lie in $Q_n(B)$. Since $x$ and $y$ are not in the closure of $A$ in $Q_n(T)$, they are not in its closure in $Q_n(B)$. So the triples belong to $\Lambda_{Q_n(B)}$, and the element lies in $Q_{n+1}(B)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:chain}]
Let $S\subseteq T$ be infinite sets. By the criterion of Tarski and Vaught we have to show the following. If a formula $\varphi(x,\bar a)$ with parameters $\bar a$ in $G(S)$ is satisfied by some $c\in G(T)$, then it is satisfied in $G(T)$ by some element of $G(S)$. By Lemma~\ref{lem:support} there are finite sets $A\subseteq S$ and $B\subseteq T$ such that $\bar a$ is in $G(A)$ and $c\in G(B)$. Since $S$ is infinite, there is a permutation $\pi$ of $T$ that exchanges the elements of $B\setminus S$ with distinct elements of $S\setminus(A\cup B)$ and fixes all other elements of $T$. Then $\pi$ fixes $A$ pointwise, and $\pi(B)\subseteq S$. So $\pi_*$ fixes $\bar a$, and $\pi_*(c)$ is an element of $G(S)$ that satisfies $\varphi(x,\bar a)$ in $G(T)$.
\end{proof}

So all groups $G(S)$ with infinite $S$ have the same first-order theory. But if $T$ is uncountable, then even the closure of one element of $G(T)$ is uncountable.

\begin{proposition}\label{prop:large}
Let $T$ be an uncountable set. Then the closure of every nontrivial element of $G(T)$ has the cardinality $\abs T$, and $G(T)$ is not quasi-minimal.
\end{proposition}

\begin{proof}
Let $a\in T$. For every $b\in T\setminus\{a\}$ consider the triple $\lambda_b=(\varnothing,b^2,a)$ in $\Lambda_{Q_0(T)}$. In $Q_1(T)$ we have $a_1=(b^2)_{\lambda_b}$ by \eqref{eq:Qplus}. So $s_b=b_{\lambda_b}$ is a square root of $a$. From $d(a)=(1+s_b)\,d(s_b)$ and $1+s_b\ne0$ we see that $s_b\in\cl(\{a\})$; here $d$ is $d_{G(T)}$. The elements $s_b$ are distinct, because $s_b$ is not in the group $\gen{b^2}_{\lambda_b}$ of the edge between $1$ and $\lambda_b$, and the vertices $\lambda_b$ are distinct. So the closure of $a$ has cardinality $\abs T$. By the properties \ref{main:hom} and~\ref{main:inv} in Theorem~\ref{thm:GS} the same holds for all nontrivial elements. The set of all square roots of $a$ is uncountable, and so is its complement, which contains $T\setminus\{a\}$. Hence $G(T)$ is not quasi-minimal.
\end{proof}

So $G(\omega_1)$ and the group $M$ of Theorem~\ref{thm:extensions}\ref{fo:qm} are two elementary extensions of $G=G(\omega)$ with different properties, as described in Section~\ref{sec:models}. In both of them the closure is given by derivations. For $M$ this holds because $M$ is the union of a chain of copies of $G$ whose closures extend each other; so, as in the case of the groups in $\mathcal Q$, the operator $\cl_M$ is that of Definition~\ref{def:closure} for the locally indicable group $M$.

\begin{remark}\label{rem:wild}
The generic type is generically stable, but the theory of $G=G(\omega)$ is not tame. Like the theory of every non-classical group it has the strict order property \cite[p.~2]{Hay}. It also has the tree property of the second kind. To see this, let $a\in Q_0$ be an element of the basis, let $p_0,\dots,p_{n-1}$ be distinct primes larger than $n$, and let $c_i=a_{\lambda_i}\in Q_1$ with $\lambda_i=(\varnothing,a^{p_i},a^{p_i})$. By \eqref{eq:Qplus} we have $c_i^{p_i}=a^{p_i}$. The groups $(Q_0)_1$ and $(Q_0)_{\lambda_i}$ generate their amalgam along $\gen{a^{p_i}}$, and so by the normal form theorem $a^m$ commutes with $c_i$ if and only if $p_i$ divides $m$. Consider the conditions ``$xa^{-j}$ commutes with $c_i$'' for $i,j<n$. Two of them with the same $i$ and different $j$, $j'$ exclude each other, because otherwise $a^{j-j'}$ would commute with $c_i$. But if we choose one number $j_i<n$ for every $i$, then $x=a^m$ satisfies all the chosen conditions, for every $m$ with $m\equiv j_i$ modulo $p_i$ for all $i$. By compactness, this means that the formula ``$xy^{-1}$ commutes with $z$'' has the tree property of the second kind. In particular, it has the independence property. The strict order property can be seen here, too: $c_0$ commutes with $a^{p_0}$, but not with $a$. So $C(a)\subsetneq C(a^{p_0})$, and an automorphism of $G$ that maps $a$ to $a^{p_0}$, which exists by homogeneity, leads to an infinite strictly increasing chain of centralizers.
\end{remark}

\section{Torsion-free modules and formal series}\label{sec:series}

From here to the end of the paper we prove Theorem~\ref{thm:good}, and on the way Theorem~\ref{thm:rigid}. In this section we take the step that was marked \ref{hard:torsion} in Section~\ref{sec:idea}. If $H$ is a closed subgroup of a locally indicable group $G$, then the augmentation module $I_{G/H}$ of the $G$-set $G/H$ embeds into a vector space over $D_G$ (Theorem~\ref{thm:closed}). For this we let $D_G$ act on formal series, that is, on functions on $G$ with well-ordered support. The values of such a function can be changed, for example by multiplying it pointwise with any other function, and it remains a formal series as long as the support does not become larger. This freedom is what we use, here and in the auxiliary Lemma~\ref{lem:twist} on tensor products.

\subsection{Modules and homology}

We first recall some notions from homological algebra and fix the notation for the rest of the paper. An introduction to the homology of groups is \cite{Br}.

Modules are left modules unless we say otherwise. A module is \emph{projective} if it is a direct summand of a free module. A \emph{projective resolution} of a module $X$ is an exact sequence $\cdots\to P_1\to P_0\to X\to0$ with projective modules $P_j$, and we say that its \emph{length} is $n$ if $P_j=0$ for all $j>n$. Let $M$ be a right module and $X$ a left module over a ring $R$. Recall that $\Tor_j^R(M,X)$ is the homology of the complex $\cdots\to M\otimes_RP_1\to M\otimes_RP_0$ at the place $j$. One can also take a resolution of $M$ in place of $X$, and short exact sequences in $M$ or in $X$ give long exact sequences. In particular, $\Tor_0^R(M,X)=M\otimes_RX$.

A tensor product without an index is taken over $\QQ$. If $X$ and $Y$ are $R_G$-modules, then $G$ acts on $X\otimes Y$ by $g(x\otimes y)=gx\otimes gy$. Let $U$ be a subgroup of $G$, let $Z$ be an $R_U$-module and $X$ an $R_G$-module. Then there is an isomorphism of $R_G$-modules
\begin{equation}\label{eq:projection}
(R_G\otimes_{R_U}Z)\otimes X\cong R_G\otimes_{R_U}(Z\otimes X),\qquad (g\otimes z)\otimes x\mapsto g\otimes(z\otimes g^{-1}x) .
\end{equation}
In particular, $\QQ[G/U]\otimes X\cong R_G\otimes_{R_U}X$. For $U=1$ we see that $R_G\otimes X$ is a free module. If $(x_b)_b$ is a basis of the vector space $X$, then the elements $1\otimes x_b$ form a basis of this module. It follows that $P\otimes X$ is projective if $P$ is projective.

For a right $R_G$-module $M$ we write $H_j(G;M)=\Tor_j^{R_G}(M,\QQ)$, where $G$ acts trivially on $\QQ$. This is the homology of $G$ with coefficients in $M$. Shapiro's lemma says that
\begin{equation}\label{eq:shapiro}
\Tor_j^{R_G}(M,R_G\otimes_{R_U}Z)\cong\Tor_j^{R_U}(M,Z) .
\end{equation}
For $Z=\QQ$ this reads $\Tor_j^{R_G}(M,\QQ[G/U])\cong H_j(U;M)$. We put $b_j(G)=\dim_\QQ H_j(G;\QQ)$; these are the \emph{Betti numbers} of $G$. So $b_1(G)$ is the dimension of $\QQ\otimes_{\mathbb{Z}}(G/[G,G])$, and a finitely generated group $G$ has an infinite cyclic quotient if and only if $b_1(G)\ge1$.

Let $I_{G/U}$ be the kernel of the map $\QQ[G/U]\to\QQ$ that sends every coset to $1$. We call it the \emph{augmentation module} of the $G$-set $G/U$. For $U=1$ this is the augmentation ideal $I_G$. The map $R_G\to\QQ[G/U]$ with $g\mapsto gU$ induces an isomorphism $I_G/R_GI_U\cong I_{G/U}$. For subgroups $U\le V\le G$ the kernel of $\QQ[G/U]\to\QQ[G/V]$ is $R_G\otimes_{R_V}I_{V/U}$, and so there is an exact sequence
\begin{equation}\label{eq:relative}
0\longrightarrow R_G\otimes_{R_V}I_{V/U}\longrightarrow I_{G/U}\longrightarrow I_{G/V}\longrightarrow0 .
\end{equation}

Now let $G$ be locally indicable. We need two more consequences of Fact~\ref{fact:hughes}. First, if $U$ is a subgroup of $G$, then $D_G$ is a direct sum of copies of $D_U$ as a right vector space over $D_U$. Hence, for every $R_U$-module $Z$,
\begin{equation}\label{eq:base-change}
\Tor_j^{R_U}(D_G,Z)\cong D_G\otimes_{D_U}\Tor_j^{R_U}(D_U,Z) .
\end{equation}
So the dimension of the left side over $D_G$ is that of $\Tor_j^{R_U}(D_U,Z)$ over $D_U$, and one of the two vanishes if and only if the other does. For the same reason, $\Tor_j^{R_U}(D_U,Z)$ is a direct summand of $\Tor_j^{R_U}(D_G,Z)$.

Secondly, the map $g\mapsto g^{-1}$ extends to an anti-automorphism of $D_G$. Indeed, consider the opposite ring of $D_G$ with the embedding of $R_G$ that maps $g$ to $g^{-1}$. In the situation of Fact~\ref{fact:hughes}, conjugation by $t$ maps the division ring generated by $R_N$ onto itself. So the powers of $t$ are also right linearly independent over it, and the opposite ring has the property in Fact~\ref{fact:hughes}. By means of this anti-automorphism, every statement about left modules has a \emph{mirror image} for right modules.

Finally, we relate the space $V_G=D_G\otimes_{R_G}I_G$ to homology. If $G\ne1$, we tensor the exact sequence $0\to I_G\to R_G\to\QQ\to0$ with $D_G$. Since $g-1$ is invertible in $D_G$ for $g\ne1$, we have $D_G\otimes_{R_G}\QQ=0$, and we obtain an exact sequence
\begin{equation}\label{eq:VG}
0\longrightarrow H_1(G;D_G)\longrightarrow V_G\longrightarrow D_G\longrightarrow0,\qquad d_G(g)\mapsto g-1 .
\end{equation}
We put $\beta(G)=\dim_{D_G}H_1(G;D_G)$. So $\dim V_G=1+\beta(G)$ if $G\ne1$, while $V_1=0$ and $\beta(1)=0$. By Lemma~\ref{lem:closure}\ref{cl:ext} and \eqref{eq:VG}, the closure of $G$ extends the closure of a subgroup $H$ if and only if the natural map $H_1(H;D_G)\to H_1(G;D_G)$ is injective.

\subsection{Formal series}

\begin{fact}[Gräter]\label{fact:series}
Let $G$ be a locally indicable group. There is a linear order on $G$ that is invariant under multiplication from the left and has the following property. Let $S_G$ be the vector space of all functions $s:G\to\QQ$ with well-ordered support, on which $G$ acts by $(gs)(k)=s(g^{-1}k)$. Then this action extends to the structure of a $D_G$-module on $S_G$.
\end{fact}

This is contained in \cite{Gr}. There it is said that $G$ has a Conradian left order (Theorem 2.13), and that for such an order $D_G$ is isomorphic over $R_G$ to a ring of endomorphisms of the space of formal series $\sum_gs(g)g$ with well-ordered support, on which $R_G$ acts by multiplication from the left (Theorem 8.1 with Corollaries 8.3 and 8.4).

For the rest of this section let $G$ be a locally indicable group, and write $R=R_G$, $D=D_G$ and $S=S_G$. We write $e\in S$ for the function with $e(1)=1$ that vanishes elsewhere. Since $D$ is a division ring, the map $D\to S$, $c\mapsto ce$, is injective.

\begin{definition}
An $R$-module $P$ is \emph{torsion-free} if the map $P\to D\otimes_RP$, $p\mapsto1\otimes p$, is injective.
\end{definition}

A module that embeds into a $D$-space $W$ is torsion-free, because the embedding extends to a $D$-linear map $D\otimes_RP\to W$. So the torsion-free modules are the submodules of $D$-spaces.

\subsection{Tensor products}

The first use of the series is the following lemma. If we tensor with an arbitrary $R$-module $X$, on which $D$ does not act, then torsion-free modules remain torsion-free, and certain injective maps remain injective.

\begin{lemma}\label{lem:twist}
Let $X$ be an $R$-module.
\begin{enumerate}[label=(\roman*)]
\item\label{tw:free} If $P$ is a torsion-free $R$-module, then $P\otimes X$ is torsion-free.
\item\label{tw:map} Let $f:P\to P'$ be a homomorphism of $R$-modules, and let $P$ be projective. If $D\otimes_RP\to D\otimes_RP'$ is injective, then so is $D\otimes_R(P\otimes X)\to D\otimes_R(P'\otimes X)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We construct homomorphisms from $D\otimes X$ to $S$. For a linear map $\lambda:X\to\QQ$ let $\Psi_\lambda:D\otimes X\to S$ be the linear map with
\[
\Psi_\lambda(c\otimes x)(g)=(ce)(g)\cdot\lambda(g^{-1}x)\qquad(c\in D,\ x\in X,\ g\in G) .
\]
The support of $\Psi_\lambda(c\otimes x)$ is contained in the support of $ce$, and so it is well-ordered. For $h\in G$ we have
\[
\Psi_\lambda(hc\otimes hx)(g)=(ce)(h^{-1}g)\cdot\lambda(g^{-1}hx)=\Psi_\lambda(c\otimes x)(h^{-1}g) .
\]
So $\Psi_\lambda$ is a homomorphism of $R$-modules. Note that $\Psi_\lambda(1\otimes x)=\lambda(x)e$.

\ref{tw:free} We first show that no nonzero $u\in D\otimes X$ lies in the kernels of all $\Psi_\lambda$. Write $u=\sum_jc_j\otimes x_j$ with linearly independent elements $x_j$ of $X$. If $\Psi_\lambda(u)=0$ for all $\lambda$, then $\lambda\bigl(g^{-1}\sum_j(c_je)(g)x_j\bigr)=0$ for all $\lambda$ and all $g\in G$. So $\sum_j(c_je)(g)x_j=0$ for all $g$, hence $c_je=0$ for all $j$, and $u=0$. So $D\otimes X$ embeds into a product of copies of the $D$-space $S$, and it is torsion-free. If $P$ is torsion-free, then it is a submodule of a direct sum of copies of $D$, and $P\otimes X$ is a submodule of a direct sum of copies of $D\otimes X$.

\ref{tw:map} There is a module $P''$ such that $P\oplus P''$ is free. We may replace $f$ by its direct sum with the identity of $P''$. So we assume that $P$ is free, with a basis $(p_i)_i$. Let $(x_b)_b$ be a basis of the vector space $X$. By \eqref{eq:projection} the elements $p_i\otimes x_b$ form a basis of the $R$-module $P\otimes X$. Let
\[
u=\sum_{i,b}c_{ib}(p_i\otimes x_b)\in D\otimes_R(P\otimes X)
\]
be in the kernel of the second map, where $c_{ib}\in D$ and almost all $c_{ib}$ are $0$. Fix indices $j$ and $a$. We show that $c_{ja}=0$. Since the first map is injective, the elements $1\otimes f(p_i)$ of $D\otimes_RP'$ are linearly independent, and there is a $D$-linear map $\theta:D\otimes_RP'\to D$ with $\theta(1\otimes f(p_j))=1$ and $\theta(1\otimes f(p_i))=0$ for $i\ne j$. Let $\lambda:X\to\QQ$ be the linear map with $\lambda(x_a)=1$ and $\lambda(x_b)=0$ for $b\ne a$. The map
\[
P'\otimes X\to S,\qquad p'\otimes x\mapsto\Psi_\lambda\bigl(\theta(1\otimes p')\otimes x\bigr)
\]
is a homomorphism of $R$-modules, and so it extends to a $D$-linear map $D\otimes_R(P'\otimes X)\to S$. This map sends the image of $u$ to $\sum_bc_{jb}\lambda(x_b)e=c_{ja}e$. Since the image of $u$ is $0$, we have $c_{ja}e=0$ and $c_{ja}=0$.
\end{proof}

\subsection{The augmentation modules of closed subgroups}

The next theorem is the heart of the paper. Later we shall apply it to closed subgroups $F$ of good groups, to see that $F$ is strong, and once more in the proof that closed subgroups are finitely generated.

\begin{theorem}\label{thm:closed}
If $H$ is a closed subgroup of the locally indicable group $G$, then the $R$-module $I_{G/H}$ is torsion-free.
\end{theorem}

\begin{proof}
Let $W=D\otimes_RI_{G/H}$, and let $q(g)\in W$ be the image of $gH-H\in I_{G/H}$. Since $I_{G/H}=I_G/RI_H$, the space $W$ is the quotient of $V_G$ by the span of $d_G(H)$, and $q(g)$ is the image of $d_G(g)$. Hence
\[
q(gh)=q(g)+g\,q(h)\qquad(g,h\in G),
\]
and since $H$ is closed, $q(g)=0$ if and only if $g\in H$. As $q(g')-q(g)=g\,q(g^{-1}g')$, we have $q(g)=q(g')$ if and only if $gH=g'H$. So the cosets of $H$ can be regarded as vectors in $W$, and $H$ itself is the vector $0$. We have to show that the other ones are linearly independent over $\QQ$.

Let $m\in I_{G/H}$ be an element whose image in $W$ is $0$. We write $m=\sum_{i=1}^na_ig_iH$ with $a_i\in\QQ$ and distinct cosets $g_iH$. Then
\begin{equation}\label{eq:two-sums}
\sum_ia_i=0\qquad\text{and}\qquad\sum_ia_iq(g_i)=0 ,
\end{equation}
and we have to show that all $a_i$ are $0$. The plan is as follows. We map $W$ to a power of $S$ such that the images of the $q(g_i)$ can be told apart by their coefficients at $1$. The images of the $q(g)$ are the differences of one function and its translates. We can apply an arbitrary map to the values of this function without losing the properties that we need, and in this way we can single out one index $i$.

For all $i<j$ the vector $q(g_i)-q(g_j)$ is not $0$. So there is a $D$-linear map $W\to D$ that sends it to $1$. We compose it with the map $D\to S$, $c\mapsto ce$. Let $z_1,\dots,z_r:G\to S$ be the compositions of $q$ with the finitely many maps $W\to S$ that we obtain in this way, and let $z=(z_1,\dots,z_r):G\to S^r$. Then $z(gh)=z(g)+g\,z(h)$, and $z(h)=0$ for $h\in H$. For $k\in G$ we write $z(g)(k)\in\QQ^r$ for the vector with the entries $z_l(g)(k)$. Let
\[
\gamma:G\to\QQ^r,\qquad \gamma(k)=z(k)(k) .
\]
From $z(k)=z(g)+g\,z(g^{-1}k)$ we obtain, by looking at the values at $k$,
\begin{equation}\label{eq:difference}
z(g)(k)=\gamma(k)-\gamma(g^{-1}k)\qquad(g,k\in G) .
\end{equation}

Now let $\varphi:\QQ^r\to\QQ$ be an arbitrary map. For $g\in G$ define a function $w(g):G\to\QQ$ by
\[
w(g)(k)=\varphi(\gamma(k))-\varphi(\gamma(g^{-1}k)) .
\]
If $z(g)(k)=0$, then $w(g)(k)=0$ by \eqref{eq:difference}. So the support of $w(g)$ is contained in the union of the supports of $z_1(g),\dots,z_r(g)$. It is well-ordered, and $w(g)\in S$. It is clear from the definition that $w(gh)=w(g)+g\,w(h)$. If $h\in H$, then $z(h)=0$, so $\gamma(k)=\gamma(h^{-1}k)$ for all $k$, and $w(h)=0$. Therefore $gH-H\mapsto w(g)$ defines a homomorphism of $R$-modules $I_{G/H}\to S$. It extends to a $D$-linear map $W\to S$, which sends $q(g)$ to $w(g)$. With \eqref{eq:two-sums} we get $\sum_ia_iw(g_i)=0$. The value of this function at $1$ is
\[
\Bigl(\sum_ia_i\Bigr)\varphi(\gamma(1))-\sum_ia_i\,\varphi(\gamma(g_i^{-1}))=-\sum_ia_i\,\varphi(\gamma(g_i^{-1})) .
\]
So $\sum_ia_i\,\varphi(\gamma(g_i^{-1}))=0$ for every map $\varphi:\QQ^r\to\QQ$.

It remains to see that the vectors $\gamma(g_i^{-1})$ are distinct. By \eqref{eq:difference} we have $z(g_i)(1)=\gamma(1)-\gamma(g_i^{-1})$. For $i<j$ one of the components of $z(g_i)-z(g_j)$ is $e$, and $e(1)=1$. So $z(g_i)(1)\ne z(g_j)(1)$, and $\gamma(g_i^{-1})\ne\gamma(g_j^{-1})$. For a given $i$ we can now choose $\varphi$ with the value $1$ at $\gamma(g_i^{-1})$ and $0$ elsewhere, and we obtain $a_i=0$.
\end{proof}

\subsection{Subgroup rigidity}\label{sec:rigidity-proof}

The theorem on $L^2$-subgroup rigidity is a direct consequence.

\begin{proof}[Proof of Theorem~\ref{thm:rigid}]
Let $H$ be a subgroup of $G$ and $\widetilde H=\cl_G(H)$. If $g\in\widetilde H$, then $d_G(g)$ is in the span of $d_G(H)$. Hence the image of $g-1$ in $I_G/RI_H$ is a torsion element, and $RI_{\widetilde H}/RI_H$ is contained in the torsion of $I_G/RI_H$. The quotient of $I_G/RI_H$ by $RI_{\widetilde H}/RI_H$ is $I_{G/\widetilde H}$. By Theorem~\ref{thm:closed} it is torsion-free, and so the torsion is not larger than $RI_{\widetilde H}/RI_H$.

It remains to compare the definitions. If $G$ is countable, then $D_G$ can be found in the ring $\mathcal U(G)$ of operators that are affiliated with the group von Neumann algebra of $G$: the ring $R_G$ generates a division ring in $\mathcal U(G)$, and this division ring has the property in Fact~\ref{fact:hughes} \cite[Corollaries 6.2 and 6.3]{JL}. In \cite{JZ} the torsion of a $\QQ[G]$-module $M$ is defined, for countable $G$, as the intersection of the kernels of all homomorphisms from $M$ to $\mathcal U(G)$. Every such homomorphism extends to a $D_G$-linear map $D_G\otimes_{\QQ[G]}M\to\mathcal U(G)$, and $D_G\subseteq\mathcal U(G)$. So the torsion of $M$ is the kernel of $M\to D_G\otimes_{\QQ[G]}M$; see also \cite[p.~2]{JZ}. Hence the definition in Section~\ref{sec:rigid} agrees with that in \cite{JZ}. For uncountable $G$ we use the definition in Section~\ref{sec:rigid}.
\end{proof}

The proof of Theorem~\ref{thm:closed} does not use that the coefficients are rational numbers. Let $G$ be a locally indicable group and $k$ a field such that $k[G]$ has a Hughes-free division ring $D$. Then $D$ acts on the space of functions $G\to k$ with well-ordered support as in Fact~\ref{fact:series} \cite[Theorem 8.1 and Corollary 8.3]{Gr}. So Theorem~\ref{thm:rigid} holds in the same form for the augmentation ideals over $k$ and the $D$-torsion, if the closure is also formed with $k[G]$ and $D$. We do not claim that the closure is the same for all fields.

\subsection{Sources}

Parts of this section are known in special cases. For maps $R\to R$, Lemma~\ref{lem:twist}\ref{tw:map} is \cite[Lemma 5.1]{JL2}. For modules $X$ of finite dimension, both statements of the lemma follow from a theorem of Kielak and Sun, by which the action of $R$ on $D\otimes X$ extends to an action of $D$ \cite[Theorem 4.3]{KS}. For the groups in Wang's theorem, which we quoted in Section~\ref{sec:rigid}, Lemma~\ref{lem:twist}\ref{tw:free} is \cite[Lemma 2.3]{Wan}. The maps $\Psi_\lambda$ are used in the same way by Le, for bi-ordered groups and with a division ring of formal series in place of $S$ \cite[proof of Proposition 3]{Le}. Wang's proof of rigidity begins, like that of Theorem~\ref{thm:closed}, with the map $q$ and the task to separate its values \cite[Theorem 2.5]{Wan}.

\section{Strong subgroups}\label{sec:strong}

We now define the first two of the three conditions on good groups, and the strong subgroups. The two main results are that closed subgroups are strong (Proposition~\ref{prop:closed-strong}) and that strong subgroups control intersections (Lemma~\ref{lem:strong}). The conditions are chosen such that they can be transferred to amalgams in Section~\ref{sec:amalgams}.

\subsection{The conditions (C1) and (C2)}

A \emph{derivation} of a ring $R$ with values in an $R$-bimodule $B$ is an additive map $\delta:R\to B$ with $\delta(rs)=\delta(r)s+r\delta(s)$. We consider the following conditions on a locally indicable group $G$.
\begin{itemize}
\item[(C1)] The trivial $R_G$-module $\QQ$ has a projective resolution of length $2$, and $H_2(G;D_G)=0$.
\item[(C2)] Every derivation of $R_G$ with values in a $D_G$-bimodule extends to a derivation of $D_G$.
\end{itemize}

Condition (C1) says that $G$ has dimension at most $2$, in the sense of homology, and that there is no homology in dimension $2$ over the division ring. The next lemma shows what follows for all modules. Condition (C2) is used only for the last part of the lemma. We state it in terms of derivations, because these are easy to extend to amalgams.

\begin{lemma}\label{lem:C1}
Let $G$ be a locally indicable group that satisfies \textup{(C1)}, and let $R=R_G$ and $D=D_G$.
\begin{enumerate}[label=(\roman*)]
\item\label{C1:dim} Every left and every right $R$-module has a projective resolution of length $2$. We have $\Tor_2^R(D,X)=0$ for every left $R$-module $X$, and $\Tor_2^R(M,D)=0$ for every right $R$-module $M$.
\item\label{C1:sub} Every subgroup of $G$ satisfies \textup{(C1)}.
\item\label{C1:fg} A projective $R$-module $P$ with $\dim_D(D\otimes_RP)<\infty$ is finitely generated.
\item\label{C1:ker} The kernel of a homomorphism between finitely generated free $R$-modules is projective and finitely generated.
\item\label{C1:tor} Suppose that $G$ also satisfies \textup{(C2)}. Then $\Tor_1^R(D,D)=0$. If $P$ is a torsion-free $R$-module, then $\Tor_1^R(D,P)=0$, and $\Tor_2^R(M,P)=0$ for every right $R$-module $M$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{C1:dim} Let $0\to P_2\to P_1\to P_0\to\QQ\to0$ be a projective resolution, and let $X$ be an $R$-module. The modules $P_i\otimes X$ are projective, and they form a resolution of $X$. The kernel of $D\otimes_RP_2\to D\otimes_RP_1$ is $H_2(G;D)=0$. By Lemma~\ref{lem:twist}\ref{tw:map} the map $D\otimes_R(P_2\otimes X)\to D\otimes_R(P_1\otimes X)$ is injective. Its kernel is $\Tor_2^R(D,X)$. The statements on right modules are the mirror images.

\ref{C1:sub} Let $U\le G$. A projective $R_G$-module is projective over $R_U$, so the trivial $R_U$-module has a projective resolution of length $2$. By \eqref{eq:shapiro} and \ref{C1:dim} we have $\Tor_2^{R_U}(D_G,\QQ)\cong\Tor_2^{R_G}(D_G,\QQ[G/U])=0$, and so $H_2(U;D_U)=0$ by \eqref{eq:base-change}.

\ref{C1:fg} Let $P\oplus P'$ be free with basis $(e_i)_{i\in I}$. The finite-dimensional space $D\otimes_RP$ is contained in the span of finitely many $e_i$, say those with $i\in I_0$. Since $R\subseteq D$, the module $P$ is contained in the free module $P_0$ with basis $(e_i)_{i\in I_0}$. The projection of $P\oplus P'$ onto $P$ is the identity on $P\subseteq P_0$. So it maps $P_0$ onto $P$, and $P$ is finitely generated.

\ref{C1:ker} Let $f:B\to B'$ be such a homomorphism, with kernel $P$, image $J$ and cokernel $Y$. By \ref{C1:dim} the kernel $P$ is projective. Since $B'$ is free, $\Tor_1^R(D,J)\cong\Tor_2^R(D,Y)=0$, and so $D\otimes_RP\to D\otimes_RB$ is injective. Now \ref{C1:fg} applies.

\ref{C1:tor} We first show that $\Tor_1^R(D,D)=0$. The idea is that a derivation on $D$, which exists by (C2), provides a left inverse of the map whose kernel is $\Tor_1^R(D,D)$. Since $R$ is an algebra over $\QQ$, the groups $\Tor_n^R(D,D)$ are the homology groups of the complex
\[
\dots\longrightarrow D\otimes R\otimes R\otimes D\longrightarrow D\otimes R\otimes D\longrightarrow D\otimes D ,
\]
whose last two maps are $a\otimes r\otimes s\otimes b\mapsto ar\otimes s\otimes b-a\otimes rs\otimes b+a\otimes r\otimes sb$ and $a\otimes r\otimes b\mapsto ar\otimes b-a\otimes rb$. Let $B$ be the cokernel of the first of them, a $D$-bimodule, and let $[a\otimes r\otimes b]$ be the image of $a\otimes r\otimes b$ in $B$. We have to show that the induced map $\mu:B\to D\otimes D$ is injective. The formula for the first map says that $\delta(r)=[1\otimes r\otimes1]$ defines a derivation $\delta:R\to B$. By (C2) it extends to a derivation $\partial:D\to B$. Let $\rho:D\otimes D\to B$ be the map with $\rho(a\otimes b)=-a\partial(b)$. Then
\[
\rho(\mu[a\otimes r\otimes b])=-ar\,\partial(b)+a\,\partial(rb)=a\,\partial(r)\,b=[a\otimes r\otimes b] .
\]
So $\mu$ is injective, and $\Tor_1^R(D,D)=0$.

Let $P$ be torsion-free, $W=D\otimes_RP$ and $Y=W/P$. The $R$-module $W$ is a direct sum of copies of $D$. So $\Tor_1^R(D,W)=0$, and $\Tor_2^R(M,W)=0$ by \ref{C1:dim}. As $\Tor_2^R(D,Y)=0$ and $\Tor_3^R(M,Y)=0$, the long exact sequences of $0\to P\to W\to Y\to0$ give the claim.
\end{proof}

A module is called \emph{finitely presented} if it is the cokernel of a homomorphism between finitely generated free modules. Lemma~\ref{lem:C1}\ref{C1:ker} implies that finitely generated submodules of free modules are finitely presented. We use below that a finitely presented module $N$ is projective if $\Tor_1^R(M,N)=0$ for all right modules $M$.

\subsection{Strong subgroups and intersections}

\begin{definition}\label{def:strong}
Let $G$ satisfy (C1). A subgroup $U$ of $G$ is \emph{strong} in $G$ if
\begin{itemize}
\item[(S1)] $\Tor_2^{R_G}(M,I_{G/U})=0$ for every right $R_G$-module $M$, and
\item[(S2)] $\Tor_1^{R_G}(D_G,I_{G/U}\otimes X)=0$ for every $R_G$-module $X$.
\end{itemize}
\end{definition}

This can be said in terms of homology. Tensor the exact sequence $0\to I_{G/U}\to\QQ[G/U]\to\QQ\to0$ with $X$, and use \eqref{eq:shapiro} and Lemma~\ref{lem:C1}\ref{C1:dim}. We see that (S1) holds if and only if $H_2(U;M)\to H_2(G;M)$ is injective for all $M$, and (S2) holds if and only if
\[
\Tor_1^{R_U}(D_G,X)\longrightarrow\Tor_1^{R_G}(D_G,X)
\]
is injective for all $X$. For $X=\QQ$ the last map is $H_1(U;D_G)\to H_1(G;D_G)$. So the case $X=\QQ$ of (S2) says that elements of $U$ that are independent for $\cl_U$ stay independent for $\cl_G$. The other modules give a similar control over the intersections of $U$ and its conjugates with all other subgroups; see part \ref{st:cosets} of the next lemma.

The trivial subgroup is strong, because then both statements are trivial. If $U$ is strong in $G$, then so are its conjugates, because $I_{G/gUg^{-1}}\cong I_{G/U}$. A strong subgroup need not be closed. For example, let $G$ be the free group on $a$ and $b$. It satisfies (C1), because $I_G$ is a free module. Let $U=\gen{a^2}$. Then $H_2(U;M)=0$ for all $M$ and $\Tor_1^{R_U}(D_G,X)=0$ for all $X$, because $R_U$ is a principal ideal domain and $D_G$ is torsion-free over it. So $U$ is strong in $G$, but its closure is $\gen a$.

\begin{lemma}\label{lem:strong}
Let $G$ satisfy \textup{(C1)}, and let $U$ be a strong subgroup of $G$.
\begin{enumerate}[label=(\roman*)]
\item\label{st:ext} The closure of $G$ extends the closure of $U$.
\item\label{st:cosets} Let $Y$ be any subgroup of $G$, let $(g_j)_j$ be representatives of the double cosets $Yg_jU$, and let $Y_j=Y\cap g_jUg_j^{-1}$. For every right $R_Y$-module $M$ the maps
\[
\bigoplus_jH_2(Y_j;M)\longrightarrow H_2(Y;M)\qquad\text{and}\qquad\bigoplus_jH_1(Y_j;D_Y)\longrightarrow H_1(Y;D_Y)
\]
are injective. In particular, $\sum_jb_2(Y_j)\le b_2(Y)$ and $\sum_j\beta(Y_j)\le\beta(Y)$, and the closure of $Y$ extends the closure of each $Y_j$.
\item\label{st:trans} If $G$ is a strong subgroup of a group $K$ that satisfies \textup{(C1)}, then $U$ is strong in $K$.
\item\label{st:pd} If $G$ and $U$ are finitely generated, then $I_{G/U}$ has a projective resolution of length $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{st:ext} This is the case $X=\QQ$ of (S2), by the remark after \eqref{eq:VG}.

\ref{st:cosets} As a $Y$-set, $G/U$ is the disjoint union of the orbits of the cosets $g_jU$, and the stabilizer of $g_jU$ in $Y$ is $Y_j$. So $\QQ[G/U]\cong\bigoplus_j\QQ[Y/Y_j]$ as $R_Y$-modules. Hence the first map is the map
\[
\Tor_2^{R_Y}(M,\QQ[G/U])\longrightarrow\Tor_2^{R_Y}(M,\QQ)
\]
that is induced by the augmentation. Its kernel is a quotient of $\Tor_2^{R_Y}(M,I_{G/U})$. This group is isomorphic to $\Tor_2^{R_G}(M\otimes_{R_Y}R_G,I_{G/U})$, by the mirror image of \eqref{eq:shapiro}, and it vanishes by (S1). In the same way, the kernel of $\bigoplus_jH_1(Y_j;D_G)\to H_1(Y;D_G)$ is a quotient of $\Tor_1^{R_Y}(D_G,I_{G/U})$. By \eqref{eq:shapiro} and \eqref{eq:projection}, this space is isomorphic to
\[
\Tor_1^{R_G}(D_G,R_G\otimes_{R_Y}I_{G/U})\cong\Tor_1^{R_G}(D_G,I_{G/U}\otimes\QQ[G/Y]) ,
\]
and it vanishes by (S2). Since $D_Y$ is a direct summand of $D_G$ as a right $R_Y$-module, the second map in the lemma is injective as well.

\ref{st:trans} By \eqref{eq:relative} and \eqref{eq:projection} there is for every $R_K$-module $X$ an exact sequence
\[
0\longrightarrow R_K\otimes_{R_G}(I_{G/U}\otimes X)\longrightarrow I_{K/U}\otimes X\longrightarrow I_{K/G}\otimes X\longrightarrow0 .
\]
By \eqref{eq:shapiro} and \eqref{eq:base-change}, the space $\Tor_1^{R_K}(D_K,\,\cdot\,)$ vanishes for the module on the left because of (S2) for $U$ in $G$, and it vanishes for the module on the right because of (S2) for $G$ in $K$. So it vanishes for the module in the middle, and this is (S2) for $U$ in $K$. For $X=\QQ$ we argue in the same way with $\Tor_2^{R_K}(M,\,\cdot\,)$ and obtain (S1).

\ref{st:pd} Let $G$ be generated by $a_1,\dots,a_n$. The homomorphism $R_G^n\to I_G$ that maps the basis to the elements $a_i-1$ is surjective. Let $N$ be the kernel of its composition with $I_G\to I_{G/U}$. The kernel of $R_G^n\to I_G$ is finitely generated by Lemma~\ref{lem:C1}\ref{C1:ker}, and the image of $N$ in $I_G$ is $R_GI_U$, which is finitely generated because $U$ is. So $N$ is a finitely generated submodule of a free module, and it is finitely presented. For every right module $M$ we have $\Tor_1^{R_G}(M,N)\cong\Tor_2^{R_G}(M,I_{G/U})=0$ by (S1). Hence $N$ is projective.
\end{proof}

\begin{remark}\label{rem:pairs}
If $G$ and $U$ are finitely generated, then (S2) follows from (S1) and the case $X=\QQ$ of (S2). Indeed, by (S1) and the proof of part \ref{st:pd} there is a projective resolution $0\to P_1\to P_0\to I_{G/U}\to0$, and we can apply Lemma~\ref{lem:twist}\ref{tw:map} to the map $P_1\to P_0$. So in this case $U$ is strong in $G$ if and only if (S1) holds and $U$ is $L^2$-independent in $G$. We need the general definition, because closed subgroups are not known to be finitely generated in advance.
\end{remark}

\subsection{Closed subgroups are strong}

The next proposition explains why the gluing in Section~\ref{sec:idea} takes place along free products $F*\gen x$. It is the point at which Theorem~\ref{thm:closed} enters.

\begin{proposition}\label{prop:closed-strong}
Let $G$ satisfy \textup{(C1)} and \textup{(C2)}, and let $F$ be a closed subgroup of $G$. Then $F$ is strong in $G$. If $x\in G\setminus F$, then the subgroup $T$ generated by $F$ and $x$ is the free product $F*\gen x$ with $\gen x$ infinite cyclic, and $T$ is strong in $G$.
\end{proposition}

\begin{proof}
Let $R=R_G$ and $D=D_G$. The proof has three steps.

\emph{The group $F$ is strong.} By Theorem~\ref{thm:closed} the module $I_{G/F}$ is torsion-free, and by Lemma~\ref{lem:twist}\ref{tw:free} so is $I_{G/F}\otimes X$ for every $R$-module $X$. So (S1) and (S2) for $F$ follow from Lemma~\ref{lem:C1}\ref{C1:tor}.

\emph{We have $T=F*\gen x$.} Let $x\in G\setminus F$, and let $T$ be generated by $F$ and $x$. We first determine the ideal $I_T$. Let $f:R\to I_{G/F}$ be the homomorphism with $f(1)=xF-F$. The space $D\otimes_RI_{G/F}$ is the quotient of $V_G$ by the span of $d_G(F)$, and $1\otimes f(1)$ is the image of $d_G(x)$ in it. This image is not $0$, because $F$ is closed and $x\notin F$. Hence the map $D\to D\otimes_RI_{G/F}$ that is induced by $f$ is injective, and so is $f$. This means that $r(x-1)\in RI_F$ holds only for $r=0$. Since $T$ is generated by $F$ and $x$, it follows that
\begin{equation}\label{eq:IT}
I_T=R_TI_F\oplus R_T(x-1),
\end{equation}
and $R_T(x-1)$ is a free module. In particular, the image of $f$ is $RI_T/RI_F$.

Now let $T'=F*\gen t$, where $\gen t$ is infinite cyclic, and let $N$ be the kernel of the homomorphism $T'\to T$ that is the identity on $F$ and maps $t$ to $x$. The group $N$ meets the conjugates of $F$ trivially. So it acts freely on the tree that belongs to $T'$ as an HNN extension of $F$, and it is a free group; see Section~\ref{sec:trees}. On the other hand, we tensor the exact sequence $0\to I_{T'}\to R_{T'}\to\QQ\to0$ with the right module $R_T=\QQ[N\backslash T']$. By the mirror image of \eqref{eq:shapiro} we obtain the exact sequence
\[
0\longrightarrow\QQ\otimes_{\mathbb{Z}}(N/[N,N])\longrightarrow R_T\otimes_{R_{T'}}I_{T'}\longrightarrow I_T\longrightarrow0 .
\]
As in the proof of Lemma~\ref{lem:V-amalgam}, the module in the middle is $(R_T\otimes_{R_F}I_F)\oplus R_T$, and by \eqref{eq:IT} the map to $I_T$ is an isomorphism. So $\QQ\otimes_{\mathbb{Z}}(N/[N,N])=0$, and the free group $N$ is trivial.

\emph{The group $T$ is strong.} By \eqref{eq:IT} there is an exact sequence $0\to R\to I_{G/F}\to I_{G/T}\to0$ with the first map $f$. As $R$ is free, (S1) for $T$ follows from (S1) for $F$. Tensor the sequence with an $R$-module $X$. Since (S2) holds for $F$, the space $\Tor_1^R(D,I_{G/T}\otimes X)$ is the kernel of $D\otimes_R(R\otimes X)\to D\otimes_R(I_{G/F}\otimes X)$. This map is injective by Lemma~\ref{lem:twist}\ref{tw:map}, applied to $f$.
\end{proof}

The second step of the proof uses neither (C1) nor (C2). So $T=F*\gen x$ holds in every locally indicable group.

\subsection{Sources}

Strong subgroups are a version with coefficients of the $L^2$-independent subgroups of Antolín and Jaikin-Zapirain, and Lemma~\ref{lem:strong}\ref{st:cosets} is modelled on their results for free groups and surface groups \cite[Proposition 5.1]{AJZ}, \cite[Proposition 2.10]{JZ}. Parts \ref{C1:sub}, \ref{C1:fg} and \ref{C1:ker} of Lemma~\ref{lem:C1} are in \cite[Section 3]{JL2}. For the fundamental groups of finite reducible two-complexes without proper powers, part \ref{C1:dim} is \cite[Theorem 1.7]{JL2}. Let $G$ be a finitely generated locally indicable group that satisfies (C1). In the language of \cite[Sections 3.4 and 4.1]{JLS}, Remark~\ref{rem:pairs} says that a finitely generated subgroup $U$ of $G$ is strong if and only if the group pair $(G,G/U)$ has cohomological dimension at most $2$ over $\QQ$ and its second $L^2$-Betti number is $0$.

\section{Intersections with strong subgroups}\label{sec:intersections}

The aim of this section is Lemma~\ref{lem:intersection}: a finitely generated strong subgroup meets every finitely generated subgroup $Y$ in a finitely generated group, whose first Betti number is at most that of $Y$. This is the property of strong subgroups that makes the amalgams in the next section locally indicable. For the statement on Betti numbers we compare two Euler characteristics, one with coefficients in $\QQ$ and one with coefficients in the division ring. This is possible because of a theorem of Eckmann.

\subsection{Two ways to compute a rank}

Let $G$ be a locally indicable group that satisfies (C1), and let $P$ be a finitely generated projective $R_G$-module. Then
\begin{equation}\label{eq:eckmann}
\dim_{D_G}(D_G\otimes_{R_G}P)=\dim_\QQ(\QQ\otimes_{R_G}P) .
\end{equation}

We explain how \eqref{eq:eckmann} follows from Eckmann's theorem. The module $P$ is isomorphic to the image of an idempotent $n\times n$ matrix $\varepsilon$ over $R_G$. The entries of $\varepsilon$ lie in $R_H$ for a finitely generated subgroup $H$ of $G$. This group satisfies (C1) by Lemma~\ref{lem:C1}\ref{C1:sub}, and neither side of \eqref{eq:eckmann} changes if we replace $G$ by $H$ and $P$ by the image of $\varepsilon$ over $R_H$. So we may assume that $G$ is countable. For $g\in G$ let $t(g)$ be the sum of the coefficients at $g$ of the diagonal entries of $\varepsilon$.

If we map all elements of $G$ to $1$, then $\varepsilon$ becomes an idempotent matrix over $\QQ$ with the trace $\sum_gt(g)$. So the right side of \eqref{eq:eckmann} is $\sum_gt(g)$.

The left side is the rank of $\varepsilon$ over $D_G$. As $G$ is countable, we can take $D_G$ in the ring $\mathcal U(G)$ of affiliated operators, as in the proof of Theorem~\ref{thm:rigid}. So this is the von Neumann rank of $\varepsilon$ \cite[Section 2.2]{JL}, that is, the von Neumann trace of the orthogonal projection $\pi$ onto the image of $\varepsilon$. The von Neumann trace has the same value on $ab$ and on $ba$, and for a matrix over $R_G$ it is the sum of the coefficients at $1$ of the diagonal entries. So the trace of $\varepsilon$ itself is $t(1)$. Since $\pi\varepsilon=\varepsilon$ and $\varepsilon\pi=\pi$, both have the same trace, and the left side of \eqref{eq:eckmann} is $t(1)$.

By (C1) the group $G$ has cohomological dimension at most $2$ over $\QQ$, because this means that the trivial module $\QQ$ has a projective resolution of length $2$. For all such groups Eckmann's theorem says that the sum of the numbers $t(g)$ over the conjugacy class of an element of infinite order is $0$ \cite[Theorem 3.3]{Eck}; in his words, the Hattori--Stallings rank of $P$ vanishes on this class. Locally indicable groups are torsion-free. Hence $\sum_gt(g)=t(1)$.

\begin{lemma}\label{lem:euler}
Let $G$ be a locally indicable group that satisfies \textup{(C1)}, and let $Y$ be a nontrivial finitely generated subgroup of $G$. Then $b_1(Y)$, $b_2(Y)$ and $\beta(Y)$ are finite, and
\[
b_1(Y)=1+\beta(Y)+b_2(Y) .
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:C1}\ref{C1:sub} we may assume that $Y=G$. Let $G$ be generated by $a_1,\dots,a_n$. Let $P$ be the kernel of the homomorphism $R_G^n\to R_G$ that maps the basis to the elements $a_i-1$. By Lemma~\ref{lem:C1}\ref{C1:ker} it is projective and finitely generated. So $0\to P\to R_G^n\to R_G\to\QQ\to0$ is a resolution of $\QQ$ by finitely generated projective modules. If we tensor it with $\QQ$ or with $D_G$, then the alternating sum of the dimensions is the same by \eqref{eq:eckmann}. In the first case it is $1-b_1(G)+b_2(G)$. In the second case it is $-\beta(G)$, because $H_0(G;D_G)=0$ and $H_2(G;D_G)=0$.
\end{proof}

\subsection{Intersections}

\begin{lemma}\label{lem:intersection}
Let $G$ be a finitely generated locally indicable group that satisfies \textup{(C1)}, and let $U$ be a finitely generated strong subgroup of $G$. If $Y$ is a finitely generated subgroup of $G$, then $Y\cap U$ is finitely generated, and $b_1(Y\cap U)\le b_1(Y)$.
\end{lemma}

\begin{proof}
Let $E=Y\cap U$. We first show that $E$ is finitely generated. The idea is to show that the module $I_{Y/E}$ has a presentation whose relations form a projective module of finite dimension over the division ring.

By Lemma~\ref{lem:strong}\ref{st:pd} the $R_G$-module $I_{G/U}$ has a projective resolution of length $1$, and this is also one over $R_Y$. The map $yE\mapsto yU$ embeds $I_{Y/E}$ into $I_{G/U}$. All $R_Y$-modules have projective resolutions of length $2$, by Lemma~\ref{lem:C1}. Recall that an $R_Y$-module $Z$ has a projective resolution of length $n$ if and only if $\mathrm{Ext}^{n+1}_{R_Y}(Z,M)=0$ for all $R_Y$-modules $M$. So the long exact sequence for $\mathrm{Ext}^\ast_{R_Y}(\,\cdot\,,M)$ shows that $\mathrm{Ext}^2_{R_Y}(I_{Y/E},M)=0$ for every $R_Y$-module $M$, and $I_{Y/E}$ has a projective resolution of length $1$ over $R_Y$.

Let $Y$ be generated by $a_1,\dots,a_n$, and let $N$ be the kernel of the composition
\[
R_Y^n\longrightarrow I_Y\longrightarrow I_{Y/E},
\]
where the first map sends the basis to the elements $a_i-1$. Then $N$ is projective. We have the exact sequence
\[
\Tor_2^{R_Y}(D_Y,\QQ)\longrightarrow\Tor_1^{R_Y}(D_Y,I_{Y/E})\longrightarrow H_1(E;D_Y)\longrightarrow H_1(Y;D_Y) .
\]
Here the first term is $H_2(Y;D_Y)=0$, and the last map is injective by Lemma~\ref{lem:strong}\ref{st:cosets}. So $\Tor_1^{R_Y}(D_Y,I_{Y/E})=0$, and $D_Y\otimes_{R_Y}N\to D_Y^n$ is injective. By Lemma~\ref{lem:C1}\ref{C1:fg}, $N$ is finitely generated. The image of $N$ in $I_Y$ is $R_YI_E$. So this left ideal is finitely generated, and there is a finitely generated subgroup $E_0$ of $E$ with $R_YI_E=R_YI_{E_0}$. If $h\in E$, then $h-1\in R_YI_{E_0}$, so $hE_0=E_0$ in $\QQ[Y/E_0]$, and $h\in E_0$. Hence $E=E_0$ is finitely generated.

If $E=1$, the inequality is trivial. Otherwise Lemma~\ref{lem:euler} and Lemma~\ref{lem:strong}\ref{st:cosets} give
\[
b_1(E)=1+\beta(E)+b_2(E)\le1+\beta(Y)+b_2(Y)=b_1(Y) .\qedhere
\]
\end{proof}

\subsection{Sources}

Jaikin-Zapirain and Linton use \eqref{eq:eckmann} for the same purpose as we do, and Lemma~\ref{lem:euler} is from their work \cite[proof of Theorem 3.11]{JL2}. For free groups and surface groups, Lemma~\ref{lem:intersection} is \cite[Proposition 5.2]{AJZ}. Its first statement also follows from the work of Jaikin-Zapirain, Linton and Sánchez-Peralta on group pairs \cite[Corollary 3.12 and Proposition 4.1]{JLS}.

\section{Amalgams along strong subgroups}\label{sec:amalgams}

In this section we glue two groups along a strong subgroup, and we show that the conditions (C1) and (C2) are preserved.

\begin{theorem}\label{thm:amalgam}
Let $G_1$ and $G_2$ be finitely generated locally indicable groups that satisfy \textup{(C1)} and \textup{(C2)}. Let $U$ be a finitely generated group that is embedded in $G_1$ and in $G_2$ as a strong subgroup. Then the amalgam $K=G_1*_UG_2$ is locally indicable and satisfies \textup{(C1)} and \textup{(C2)}, and $G_1$ and $G_2$ are strong in $K$.
\end{theorem}

The proof takes the whole section. The first and hardest step is that $K$ is locally indicable. Only then is the division ring $D_K$ at our disposal, and only then do the other statements make sense.

Let $\T$ be the Bass--Serre tree of the amalgam, as in Section~\ref{sec:trees}. The stabilizers $K_v$ of the vertices $v$ are the conjugates of $G_1$ and $G_2$, and the stabilizers $K_e$ of the edges $e$ are the conjugates of $U$. If $v$ is an end of $e$, then $K_e$ is a finitely generated strong subgroup of $K_v$. So, by Lemma~\ref{lem:intersection}, for every finitely generated subgroup $Y$ of $K_v$ the group $Y\cap K_e$ is finitely generated, and
\begin{equation}\label{eq:at-vertex}
b_1(Y\cap K_e)\le b_1(Y) .
\end{equation}

\subsection{The amalgam is locally indicable}\label{sec:li}

This is the step that was marked \ref{hard:li} in Section~\ref{sec:idea}. Let $L$ be a nontrivial finitely generated subgroup of $K$. We have to show that $b_1(L)\ge1$. For a vertex or an edge $z$ of $\T$ let $L_z=L\cap K_z$. Since $L$ is finitely generated, there is an $L$-invariant subtree $\T'$ of $\T$ such that the graph $\Gamma=L\backslash\T'$ is finite. For example, let $\T'$ be the union of all translates by elements of $L$ of the paths from a fixed vertex $v_0$ to the vertices $av_0$, where $a$ runs through a finite set of generators of $L$. The group $L$ maps onto the fundamental group of the graph $\Gamma$, which is free. If $\Gamma$ is not a tree, then this gives $b_1(L)\ge1$. So let $\Gamma$ be a tree. Then there is a finite subtree $\Delta$ of $\T'$ that maps isomorphically onto $\Gamma$, and $L$ is the tree product of the groups $L_v$, for the vertices $v$ of $\Delta$, along the groups $L_e$, for the edges $e$ of $\Delta$. If $\Delta$ has only one vertex $v$, then $L=L_v$ is a subgroup of the locally indicable group $K_v$, and so $b_1(L)\ge1$. We may therefore assume that $\Delta$ has an edge.

If the groups $L_v$ were finitely generated, then we could finish at once. A tree with $n$ edges has $n+1$ vertices. If we choose a vertex $r$ with $L_r\ne1$, then every other vertex $v$ has an edge $e$ that leads from $v$ towards $r$, and $b_1(L_e)\le b_1(L_v)$ by \eqref{eq:at-vertex}. The space $H_1(L;\QQ)$ is the cokernel of a map from the sum of the spaces $H_1(L_e;\QQ)$ to the sum of the spaces $H_1(L_v;\QQ)$. So its dimension is at least $b_1(L_r)$, and $b_1(L_r)\ge1$ because $K_r$ is locally indicable. But at this point we do not yet know that the groups $L_v$ and $L_e$ are finitely generated. We therefore approximate them from below by finitely generated groups, in such a way that the tree products of the approximations have $L$ as their limit, and that this computation is possible again and again.

The group $L$ is generated by finitely many elements of the groups $L_v$. So for the vertices $v$ of $\Delta$ there are finitely generated subgroups $Y^0_v\le L_v$ that together generate $L$. Since $L\ne1$, we can choose them such that $Y^0_r\ne1$ for some vertex $r$, which we call the root. Let $E^0_e=1$ for every edge $e$ of $\Delta$. From these groups we construct, step by step, finitely generated groups $Y^i_v\le L_v$ and $E^i_e\le L_e$ for $i=0,1,2,\dots$ such that $E^i_e\le Y^i_v$ if $v$ is an end of $e$. In step $i$ we choose an edge $e$ and a direction on $e$, say from $v$ to $w$. We put
\[
E^{i+1}_e=Y^i_v\cap K_e\qquad\text{and}\qquad Y^{i+1}_w=\gen{Y^i_w,E^{i+1}_e},
\]
and all other groups remain as they are. By Lemma~\ref{lem:intersection} the new groups are finitely generated, and they contain the old ones. The edges and directions are chosen in rounds. In every round we first take each edge once in the direction towards the root, and an edge that is farther from the root comes before an edge that is nearer to it. Then we take each edge once in the direction away from the root.

Let $P^i$ be the tree product of the groups $Y^i_v$ along the groups $E^i_e$. The inclusions induce homomorphisms $P^0\to P^1\to P^2\to\cdots$, and compatible homomorphisms $P^i\to L$.

\begin{claim}
We have $b_1(P^i)\ge1$ for all $i$.
\end{claim}

\begin{proof}
The map $P^i\to P^{i+1}$ is surjective, because the elements of $E^{i+1}_e$ that are added to $Y^i_w$ are identified in $P^{i+1}$ with elements of $Y^i_v$. So the numbers $b_1(P^i)$ do not increase, and it is enough to find infinitely many $i$ with $b_1(P^i)\ge1$. Let $i$ be a moment at which, in some round, all edges have been taken in the direction towards the root. Let $v\ne r$ be a vertex, and let $e$ be the edge at $v$ in the direction towards $r$. When $e$ was taken, the group at $e$ became the intersection of $K_e$ with the group at $v$. After that the group at $v$ did not change, because the edges that lead to $v$ from the other side had been taken before. So $E^i_e=Y^i_v\cap K_e$, and $b_1(E^i_e)\le b_1(Y^i_v)$ by \eqref{eq:at-vertex}. Now $H_1(P^i;\QQ)$ is the cokernel of $\bigoplus_eH_1(E^i_e;\QQ)\to\bigoplus_vH_1(Y^i_v;\QQ)$. Hence
\[
b_1(P^i)\ge\sum_vb_1(Y^i_v)-\sum_eb_1(E^i_e)\ge b_1(Y^i_r)\ge1 .
\]
The last inequality holds because $Y^i_r$ is a nontrivial finitely generated subgroup of the locally indicable group $K_r$.
\end{proof}

\begin{claim}
The group $L$ is the direct limit of the groups $P^i$.
\end{claim}

\begin{proof}
Let $Y_v$ be the union of the groups $Y^i_v$ and $E_e$ the union of the groups $E^i_e$. The limit of the $P^i$ is the tree product of the $Y_v$ along the $E_e$. If $v$ is an end of $e$, then $E_e=Y_v\cap K_e$. Indeed, an element of $Y_v\cap K_e$ belongs to $Y^i_v\cap K_e$ for some $i$, and so it belongs to the group at $e$ after the next step in which $e$ is taken in the direction from $v$. Hence $E_e=Y_v\cap L_e$, and by the consequence of the normal form theorem in Section~\ref{sec:trees} the map from the limit to $L$ is injective. It is surjective by the choice of the groups $Y^0_v$.
\end{proof}

Homology commutes with direct limits. So $H_1(L;\QQ)$ is the limit of the spaces $H_1(P^i;\QQ)$, which have finite dimensions, are not $0$, and are connected by surjective maps. From some $i$ on, these maps are isomorphisms. Therefore $b_1(L)\ge1$, and $K$ is locally indicable.

\subsection{Condition (C1), and the vertex groups are strong}

These two statements follow from a description of the module $I_{K/G_1}$.

\begin{lemma}
We have $I_{K/G_1}\cong R_K\otimes_{R_{G_2}}I_{G_2/U}$.
\end{lemma}

\begin{proof}
The tree $\T$ gives the exact sequence
\[
0\longrightarrow\QQ[K/U]\longrightarrow\QQ[K/G_1]\oplus\QQ[K/G_2]\longrightarrow\QQ\longrightarrow0,
\]
where the first map sends $kU$ to $(kG_1,-kG_2)$ and the second adds the coefficients. Let $J=R_K\otimes_{R_{G_2}}I_{G_2/U}$ be the kernel of $\QQ[K/U]\to\QQ[K/G_2]$. The projection to the first summand is injective on the image of $J$, and it maps $J$ onto the set of all $a\in\QQ[K/G_1]$ such that $(a,0)$ is in the kernel of the second map. This set is $I_{K/G_1}$.
\end{proof}

By Lemma~\ref{lem:strong}\ref{st:pd} the module $I_{G_2/U}$ has a projective resolution of length $1$ over $R_{G_2}$. So $I_{K/G_1}$ has one over $R_K$. The module $\QQ[K/G_1]=R_K\otimes_{R_{G_1}}\QQ$ has a projective resolution of length $2$. Hence the exact sequence $0\to I_{K/G_1}\to\QQ[K/G_1]\to\QQ\to0$ shows that $\QQ$ has a projective resolution of length $2$ over $R_K$. The same sequence gives the exact sequence
\[
\Tor_2^{R_K}(D_K,\QQ[K/G_1])\longrightarrow H_2(K;D_K)\longrightarrow\Tor_1^{R_K}(D_K,I_{K/G_1}) .
\]
By \eqref{eq:shapiro} the first term is $H_2(G_1;D_K)$ and the last one is $\Tor_1^{R_{G_2}}(D_K,I_{G_2/U})$. By \eqref{eq:base-change} both vanish, the first by (C1) for $G_1$ and the second by (S2) for $U$ in $G_2$. So $K$ satisfies (C1).

For every $R_K$-module $X$ we have $I_{K/G_1}\otimes X\cong R_K\otimes_{R_{G_2}}(I_{G_2/U}\otimes X)$ by \eqref{eq:projection}. So (S1) and (S2) for $G_1$ in $K$ follow from (S1) and (S2) for $U$ in $G_2$, again by \eqref{eq:shapiro} and \eqref{eq:base-change}. By symmetry, $G_2$ is strong in $K$ as well.

\subsection{Condition (C2)}\label{sec:C2}

To extend derivations we need to know how the division ring $D_K$ is built from $D_{G_1}$ and $D_{G_2}$. Let $C$ be the amalgam of the rings $D_{G_1}$ and $D_{G_2}$ over $D_U$, that is, their coproduct in the category of rings that contain $D_U$. There is a natural homomorphism $C\to D_K$.

\begin{fact}\label{fact:coproduct}
Every homomorphism from $C$ to a ring $E$ that maps all square matrices over $C$ that are invertible over $D_K$ to invertible matrices over $E$ extends to a unique homomorphism $D_K\to E$.
\end{fact}

To see this, call an $n\times n$ matrix over $C$ full if it is not the product of an $n\times r$ matrix and an $r\times n$ matrix with $r<n$. The ring $C$ is a free ideal ring, that is, its left ideals and its right ideals are free modules of unique rank \cite[Corollary 2.12]{Be}. So the ring that one obtains from $C$ by formally inverting all full matrices is a division ring, the universal field of fractions of $C$ \cite[Theorem 7.5.13 and Corollary 7.5.14]{Co}. By \cite[Lemma 7.6]{FS} this division ring is isomorphic to $D_K$ over $R_K$. The isomorphism is the identity on $D_{G_1}$ and on $D_{G_2}$, because these rings are generated by $R_{G_1}$ and $R_{G_2}$, and so it is one over $C$. A matrix that is not full is not invertible over a division ring, so the full matrices are exactly the square matrices that are invertible over $D_K$.

Now let $B$ be a $D_K$-bimodule and $\delta:R_K\to B$ a derivation. We have to extend $\delta$ to $D_K$. Let $E$ be the ring $D_K\oplus B$ with the multiplication $(a,b)(a',b')=(aa',ab'+ba')$. A map $\partial$ from a subring of $D_K$ to $B$ is a derivation if and only if $a\mapsto(a,\partial(a))$ is a homomorphism of rings.

For $i=1,2$ the restriction of $\delta$ to $R_{G_i}$ extends to a derivation $\partial_i:D_{G_i}\to B$, by (C2) for $G_i$. We have $\partial_1=\partial_2$ on $D_U$, because $R_U$ generates $D_U$ as a division ring and $\partial_i(a^{-1})=-a^{-1}\partial_i(a)a^{-1}$. So the two homomorphisms $D_{G_i}\to E$, $a\mapsto(a,\partial_i(a))$, agree on $D_U$. They define a homomorphism $C\to E$. If a square matrix over $C$ is invertible over $D_K$, then its image over $E$ is invertible, because $B$ is an ideal of $E$ with $B^2=0$ and $E/B=D_K$. By Fact~\ref{fact:coproduct} the homomorphism extends to a homomorphism $D_K\to E$. Its first component is a ring endomorphism of $D_K$ that is the identity on $R_K$, and so it is the identity. Hence its second component is a derivation $D_K\to B$. It extends $\delta$, since it agrees with $\delta$ on $G_1$ and on $G_2$.

This completes the proof of Theorem~\ref{thm:amalgam}.

\subsection{Sources}

The argument for (C2) is that of \cite[Theorem 7.5.17]{Co}. For torsion-free groups of cohomological dimension $2$ over $\QQ$ that satisfy the strong Atiyah conjecture, local indicability follows from the vanishing of the second $L^2$-Betti number \cite[Theorem 3.11]{JL2}. A recent preprint of Peng and Wu states as a theorem that the fundamental groups of all graphs of locally indicable groups satisfy this conjecture \cite[Theorem 1.1]{PW}. We do not use it.

\section{Closed subgroups are finitely generated}\label{sec:closed}

In this section we define good groups and prove Theorem~\ref{thm:good}. Most of its parts follow quickly from the last sections. The hard part is the step that was marked \ref{hard:fg} in Section~\ref{sec:idea}: if we glue good groups along finitely generated strong subgroups, then the closed subgroups of the new group are finitely generated.

\subsection{Good groups}

The third condition on a locally indicable group $G$ is the following.
\begin{itemize}
\item[(C3)] Every closed subgroup of $G$ is finitely generated.
\end{itemize}

\begin{definition}\label{def:good}
A group is \emph{good} if it is finitely generated and locally indicable and satisfies \textup{(C1)}, \textup{(C2)} and \textup{(C3)}.
\end{definition}

\begin{proof}[Proof of Theorem~\ref{thm:good}\ref{good:closed} and \ref{good:ext}]
Let $F$ be a closed subgroup of the good group $G$. By (C3) it is finitely generated. The other statements in \ref{good:closed} are Proposition~\ref{prop:closed-strong}. Part \ref{good:ext} is contained in Lemma~\ref{lem:strong}\ref{st:cosets}, because $Y\cap U$ is one of the groups $Y_j$ there. For $Y=G$ we obtain the last statement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:good}\ref{good:free}]
The trivial group is good, with $D_1=\QQ$. Let $G$ be infinite cyclic, generated by $t$. Then $R_G=\QQ[t,t^{-1}]$ is a principal ideal domain and $D_G=\QQ(t)$. So $\QQ$ has a free resolution of length $1$, and (C1) holds. If $\delta:R_G\to B$ is a derivation into a $D_G$-bimodule, then $a\mapsto(a,\delta(a))$ is a homomorphism from $R_G$ to the ring $D_G\oplus B$ with $B^2=0$ as in Section~\ref{sec:C2}. It maps nonzero elements to invertible elements, and so it extends to $D_G$. This gives (C2). A free group of rank $n+1$ is the amalgam of a free group of rank $n$ and an infinite cyclic group along the trivial group, which is strong. So, by induction and Theorem~\ref{thm:amalgam}, free groups of finite rank satisfy (C1) and (C2).

Let $F$ be a closed subgroup of a free group $G$ of rank $n$. By Proposition~\ref{prop:closed-strong} it is strong in $G$. So the closure of $G$ extends that of $F$, and $\dim V_F\le\dim V_G=n$. Since $F$ is free, its rank is $\dim V_F$ by Lemma~\ref{lem:V-amalgam}. So $F$ is finitely generated.
\end{proof}

\subsection{Reduction to two vertices}

It remains to prove part \ref{good:trees} of the theorem. Let $\Delta$ be a finite tree, with good groups $G_v$ at the vertices and finitely generated groups $T_e$ at the edges that are strong in the groups at both ends. For a subtree $\Delta_0$ let $K(\Delta_0)$ be the tree product over $\Delta_0$. We have to show that $K(\Delta)$ is good and that all groups $K(\Delta_0)$ are strong in it. We first show that it is enough to do this for trees with two vertices.

We use induction on the number of vertices. For one vertex there is nothing to show. Otherwise let $\Delta_0$ be a subtree of $\Delta$. As every group is strong in itself, we may assume that $\Delta_0\ne\Delta$. A vertex $w$ of $\Delta$ with the greatest distance from $\Delta_0$ lies on only one edge $e$ and does not belong to $\Delta_0$. Let $v$ be the other end of $e$, and let $\Delta'$ be the subtree that remains if we remove $w$ and $e$. By induction, $K(\Delta')$ is good, and $G_v$ and $K(\Delta_0)$ are strong in it. The group $T_e$ is strong in $G_v$, and hence it is strong in $K(\Delta')$, by Lemma~\ref{lem:strong}\ref{st:trans}. Now $K(\Delta)$ is the amalgam of $K(\Delta')$ and $G_w$ along $T_e$. If the theorem holds for trees with two vertices, then $K(\Delta)$ is good and $K(\Delta')$ is strong in it. By Lemma~\ref{lem:strong}\ref{st:trans} again, $K(\Delta_0)$ is strong in $K(\Delta)$.

So let $K=G_1*_UG_2$, where $G_1$ and $G_2$ are good and $U$ is finitely generated and strong in both. By Theorem~\ref{thm:amalgam}, $K$ is locally indicable and satisfies (C1) and (C2), and $G_1$ and $G_2$ are strong in $K$. So $U$ is strong in $K$, too. Only (C3) for $K$ remains. For the rest of this section let $L$ be a closed subgroup of $K$. We have to show that $L$ is finitely generated, and we may assume that $L\ne1$. By Proposition~\ref{prop:closed-strong}, $L$ is strong in $K$.

\subsection{The graph of groups of a closed subgroup}

As in Section~\ref{sec:amalgams}, let $\T$ be the Bass--Serre tree of the amalgam, and let $K_z$ be the stabilizer of a vertex or an edge $z$. We put $L_z=L\cap K_z$, and we consider the graph $\Gamma=L\backslash\T$, which may be infinite. If $v$ is a vertex, then $L_v$ is closed in $K_v$ by Lemma~\ref{lem:closure}\ref{cl:sub}, and so it is finitely generated by (C3) for $K_v$. If $v$ is an end of the edge $e$, then $L_e=L_v\cap K_e$ is finitely generated by Lemma~\ref{lem:intersection}. So $L$ is the fundamental group of a graph of finitely generated groups on $\Gamma$. The plan is to show that $L_e=1$ for all but finitely many edges $e$ of $\Gamma$, and that $b_1(L)$ is finite. Then $L$ is the free product of a finitely generated group and of groups $L_v$, and only finitely many of these can be different from $1$, because each of them contributes to $b_1(L)$.

We use the following notation. For a connected subgraph $\Gamma_0$ of $\Gamma$ choose a connected component $\T_0$ of its preimage in $\T$, and let $L(\Gamma_0)$ be the group of all $l\in L$ with $l\T_0=\T_0$. If $z$ is a vertex or an edge of $\T_0$, then $L_z\le L(\Gamma_0)$. The group $L(\Gamma_0)$ acts on the tree $\T_0$ with the quotient $\Gamma_0$, so it is the fundamental group of the graph of groups on $\Gamma_0$ that is given by the groups $L_z$. If we fix a vertex $v_0$ of $\T$ and always choose the component that contains $v_0$, then $L$ is the directed union of the groups $L(\Gamma_0)$ for the finite connected subgraphs $\Gamma_0$ that contain the image of $v_0$. Indeed, $l\in L(\Gamma_0)$ if $\Gamma_0$ contains the image of the path from $v_0$ to $lv_0$. For finite $\Gamma_0$ the group $L(\Gamma_0)$ is finitely generated.

If a group $L$ acts on a tree and no element of it inverts an edge, then the chain complex of the tree is an exact sequence of permutation modules. The subgroups of $K$ invert no edge of $\T$, because every edge connects a coset of $G_1$ with a coset of $G_2$. With \eqref{eq:shapiro} the exact sequence gives, for every right $R_L$-module $M$, the long exact sequence
\begin{equation}\label{eq:MV}
\cdots\longrightarrow A_j\longrightarrow B_j\longrightarrow H_j(L;M)\longrightarrow A_{j-1}\longrightarrow B_{j-1}\longrightarrow\cdots
\end{equation}
with $A_j=\bigoplus_eH_j(L_e;M)$ and $B_j=\bigoplus_vH_j(L_v;M)$, where $e$ and $v$ run through representatives of the orbits of edges and vertices.

\begin{lemma}\label{lem:betti}\leavevmode
\begin{enumerate}[label=(\roman*)]
\item\label{be:edges} We have $\beta(L_e)=0$ and $b_2(L_e)=0$ for all but finitely many edges $e$ of $\Gamma$.
\item\label{be:one} We have $b_1(L)\le1+\beta(K)+b_2(K)$. In particular, $b_1(L)$ is finite, and so is the first Betti number $b_1(\Gamma)$ of the graph $\Gamma$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{be:edges} The edges of $\T$ are the cosets $kU$. So the edges of $\Gamma$ correspond to the double cosets $LkU$, and the group $L_e$ of the edge $e=kU$ is conjugate to $U\cap k^{-1}Lk$. Since $L$ is strong in $K$, Lemma~\ref{lem:strong}\ref{st:cosets} says that the sum of the numbers $\beta(U\cap k^{-1}Lk)$ is at most $\beta(U)$, and that the sum of the numbers $b_2(U\cap k^{-1}Lk)$ is at most $b_2(U)$. These bounds are finite: for $U=1$ they are $0$, and otherwise this is Lemma~\ref{lem:euler}.

\ref{be:one} Let $\Gamma_0$ be a finite connected subgraph of $\Gamma$ that contains all edges of $\Gamma$ for which $\beta(L_e)$ or $b_2(L_e)$ is not $0$, and let $L_0=L(\Gamma_0)$. We claim that the maps
\[
H_2(L_0;\QQ)\longrightarrow H_2(L;\QQ)\qquad\text{and}\qquad H_1(L_0;D_K)\longrightarrow H_1(L;D_K)
\]
are injective. We compare the sequence \eqref{eq:MV} for $L_0$ and its tree $\T_0$ with that for $L$ and $\T$, for $(j,M)=(2,\QQ)$ and for $(j,M)=(1,D_K)$. We take the representatives for the edges and vertices of $\Gamma_0$ in $\T_0$. Then the direct sums for $L_0$ are the partial sums over the edges and vertices of $\Gamma_0$. So the maps between the terms $B_j$ and between the terms $A_{j-1}$ are injective, and the map between the terms $A_j$ is bijective by the choice of $\Gamma_0$. By the four lemma, $H_j(L_0;M)\to H_j(L;M)$ is injective.

So $b_2(L_0)\le b_2(L)$ and $\beta(L_0)\le\beta(L)$. Since $L$ is strong in $K$, Lemma~\ref{lem:strong}\ref{st:cosets} with $Y=K$ gives $b_2(L)\le b_2(K)$ and $\beta(L)\le\beta(K)$. The group $L_0$ is finitely generated. If $L_0\ne1$, then Lemma~\ref{lem:euler} yields $b_1(L_0)\le1+\beta(K)+b_2(K)$, and for $L_0=1$ this is trivial. Since $L$ is the directed union of such groups $L_0$, the same bound holds for $b_1(L)$. Finally, $L$ maps onto the fundamental group of the graph $\Gamma$, which is free of rank $b_1(\Gamma)$.
\end{proof}

\subsection{Almost all edge groups are trivial}

The next lemma says that $L$ meets only finitely many conjugates of $U$, up to conjugation by elements of $L$, in a nontrivial group. Here we use that $L$ is closed, and not only that it is strong: Theorem~\ref{thm:closed} is applied to $L$ itself.

\begin{lemma}\label{lem:loops}
Let $k$ run through representatives of the double cosets $LkU$. Then
\[
\sum_kb_1(U\cap k^{-1}Lk)\le b_1(L)+b_2(K)+b_1(U) .
\]
Consequently, $L_e=1$ for all but finitely many edges $e$ of $\Gamma$.
\end{lemma}

\begin{proof}
Conjugation by $k$ maps $U\cap k^{-1}Lk$ into $L$. This gives a map from $\bigoplus_kH_1(U\cap k^{-1}Lk;\QQ)$ to $H_1(L;\QQ)$, and we show that the dimension of its kernel is at most $b_2(K)+b_1(U)$. We write $R$ and $D$ for $R_K$ and $D_K$. Let $J=I_{K/U}$, let $P$ be the right $R$-module $\QQ[L\backslash K]$, and let $P_0$ be the kernel of the map $P\to\QQ$ that sends every coset to $1$. We first show that
\begin{equation}\label{eq:TorPJ}
\Tor_1^R(P_0,J)=0 .
\end{equation}
Since $L$ is closed, the module $I_{K/L}$ is torsion-free by Theorem~\ref{thm:closed}. The map $kL\mapsto Lk^{-1}$ turns it into the right module $P_0$, and so $P_0$ is torsion-free as well. So it is a submodule of the $D$-space $W=P_0\otimes_RD$, which is a direct sum of copies of $D$. Consider the exact sequence
\[
\Tor_2^R(W/P_0,J)\longrightarrow\Tor_1^R(P_0,J)\longrightarrow\Tor_1^R(W,J) .
\]
Since $U$ is strong in $K$, the first term vanishes by (S1) and the last one by (S2). This gives \eqref{eq:TorPJ}.

Now we bound $\Tor_1^R(P,J)$. By \eqref{eq:TorPJ} and the exact sequence $0\to P_0\to P\to\QQ\to0$, it embeds into $\Tor_1^R(\QQ,J)$. The exact sequence $0\to J\to\QQ[K/U]\to\QQ\to0$ gives the exact sequence
\[
H_2(K;\QQ)\longrightarrow\Tor_1^R(\QQ,J)\longrightarrow H_1(U;\QQ) .
\]
So the dimension of $\Tor_1^R(P,J)$ is at most $b_2(K)+b_1(U)$. The same sequence for $J$ gives the exact sequence
\[
\Tor_1^R(P,J)\longrightarrow\Tor_1^R(P,\QQ[K/U])\longrightarrow\Tor_1^R(P,\QQ) .
\]
By the mirror image of \eqref{eq:shapiro} the last term is $H_1(L;\QQ)$. By \eqref{eq:shapiro} the term in the middle is $\Tor_1^{R_U}(P,\QQ)$. As a right $R_U$-module, $P$ is the direct sum of the modules $\QQ[(U\cap k^{-1}Lk)\backslash U]$, and so the term in the middle is $\bigoplus_kH_1(U\cap k^{-1}Lk;\QQ)$. This proves the inequality.

The right side of the inequality is finite by Lemma~\ref{lem:betti} and Lemma~\ref{lem:euler}, and $b_1(U)=0$ if $U=1$. If $e=kU$, then $L_e$ is conjugate to $U\cap k^{-1}Lk$. We have seen that this group is finitely generated. As $K$ is locally indicable, $b_1(L_e)\ge1$ if $L_e\ne1$. So $L_e\ne1$ for only finitely many edges $e$ of $\Gamma$.
\end{proof}

\subsection{End of the proof}

\begin{proof}[Proof of Theorem~\ref{thm:good}\ref{good:trees}]
We have reduced the theorem to the statement that the closed subgroup $L$ of $K=G_1*_UG_2$ is finitely generated. By Lemma~\ref{lem:loops} only finitely many edges $e$ of $\Gamma$ have $L_e\ne1$, and by Lemma~\ref{lem:betti} the number $b_1(\Gamma)$ is finite. So there is a finite connected subgraph $\Gamma_1$ of $\Gamma$ that contains all edges $e$ with $L_e\ne1$ and that has the same first Betti number as $\Gamma$. Then $\Gamma$ arises from $\Gamma_1$ by attaching trees, and all edges of these trees carry the trivial group. Hence $L$ is the free product of $L(\Gamma_1)$ and of conjugates of the groups $L_v$, where $v$ runs through the vertices of $\Gamma$ outside $\Gamma_1$. It follows that
\[
b_1(L)=b_1(L(\Gamma_1))+\sum_vb_1(L_v),
\]
and this number is finite by Lemma~\ref{lem:betti}. The groups $L_v$ are finitely generated, and $K$ is locally indicable. So $b_1(L_v)\ge1$ if $L_v\ne1$, and only finitely many of the groups $L_v$ in the sum are different from $1$. As $L(\Gamma_1)$ is finitely generated, so is $L$.
\end{proof}

With this, Theorem~\ref{thm:good} is proved, and so are Theorems~\ref{thm:main} and~\ref{thm:chain}.

\end{document}